\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}

\usepackage{microtype,booktabs,array}
\usepackage[margin=1.14in,top=1.13in,bottom=1.12in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{1C5265}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Planar unit distances and real sum-product bounds from a common family of number fields},
  pdfauthor={Brian Yu},
  pdfsubject={One arithmetic family for the planar unit distance and real sum-product exponents},
  pdfkeywords={planar unit distance exponent, 84a, 1.048048, real sum-product exponent, 84b, 1.898969, number fields, Golod-Shafarevich}]{hyperref}
\newcommand{\running}{Number field towers}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\eps}{\varepsilon}

\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\Norm}{\mathrm N}

\newcommand{\asrc}[2]{\href{https://github.com/spiderduckpig/planar-unit-distances-1048048/blob/8c5d817589d5ce0c64b8577347da6f4b0590650c/#1}{#2}}

\newcommand{\asourcefoot}{\par\smallskip\noindent
  \textit{Formal proof.} \asrc{Solution.lean\#L31-L37}{Lean theorem statement and proof}
  \enspace$\cdot$\enspace \href{https://github.com/spiderduckpig/planar-unit-distances-1048048/tree/8c5d817589d5ce0c64b8577347da6f4b0590650c}{full source at \texttt{8c5d817589}}.}

\newcommand{\bsrc}[2]{\href{https://github.com/spiderduckpig/real-sum-product-1898969/blob/eb2089e0feb21988d1a6eda163854896fd91997d/#1}{#2}}

\newcommand{\bsourcefoot}{\par\smallskip\noindent
  \textit{Formal proof.} \bsrc{Solution.lean\#L26-L31}{Lean theorem statement and proof}
  \enspace$\cdot$\enspace \href{https://github.com/spiderduckpig/real-sum-product-1898969/tree/eb2089e0feb21988d1a6eda163854896fd91997d}{full source at \texttt{eb2089e0fe}}.}

\newcommand{\bt}[2]{\asrc{UnitDistance/BinaryTower/#1.lean}{#2}}
\newcommand{\geom}[2]{\bt{ProfileDirect/Geometry/#1}{#2}}
\newcommand{\alg}{\mathcal A}
\newcommand{\I}{\mathfrak a}
\newcommand{\cost}{\mathcal C}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\spref}[2]{\bsrc{UnitDistance/SumProduct/#1.lean}{#2}}
\newcommand{\wide}[2]{\bsrc{UnitDistance/SumWide/#1.lean}{#2}}
\newcommand{\bbE}{\mathbb E}
\newcommand{\calI}{\mathcal I}
\newcommand{\calP}{\mathcal P}
\newcommand{\calS}{\mathcal S}
\newcommand{\T}{\mathcal T}
\newcommand{\Zer}{D_0}

\title{\vspace{-2.1em}\bfseries\LARGE Planar unit distances and real sum-product bounds\\from a common family of number fields}

\author{Brian Yu}
\date{\small December 2026}

\begin{document}
\maketitle
\begin{abstract}
We give a lower bound of $1.048048$ for the exponent in the
planar Erd\H{o}s unit distance problem (item 84a) and an upper bound
of $1.898969$ for the real sum-product exponent (item 84b).
One number field construction gives both bounds. We build quadratic
extensions $K/F$ with root discriminant below $62.7194$, a real
embedding of $F$ and $[F:\mathbb Q]/18$ split primes of norm $729$.
The key step is to identify a common relation in the ramification
constraints at two primes above $2$. The split primes supply unit
directions in the plane and signed orders in the real construction.
A symmetry of the latter gives arbitrarily large sets of positive
real algebraic integers with $2|A+A|+|A-A|+|AA|<|A|^{1.898969}$.
We give a Lean formalization of both exponent bounds.
\end{abstract}

\section{Two exponents from one family}\label{sec:start}

Start with two primes of norm $27$ exchanged by complex conjugation.
By forcing both Frobenius elements to have order two we obtain
pairs of primes of norm $27^2=729$ in extensions of growing degree.
The two valuations in each pair help us construct unit directions
in the plane. In the fixed field they become a single valuation
at which we can prescribe the orders of real algebraic integers.

\subsection{Planar unit distances}

Let $e(U)$ count unordered pairs of distinct points of a finite planar
set $U$ at Euclidean distance one. Put
\[
 u(n)=\max_{|U|=n} e(U),\qquad
 C_{84a}=\limsup_{n\to\infty}\frac{\log u(n)}{\log n}.
\]
The exponent is the lower-bound problem in item 84a of the
optimization problems collection \cite{Tao}. We use the identification
of the plane with $\C$.

\begin{theorem}[84a]\label{th:planar}
There are finite sets $U_j\subset\C$ such that
\[
 |U_j|\longrightarrow\infty,\qquad
 \frac{e(U_j)}{|U_j|^{1048048/1000000}}\longrightarrow\infty .
\]
Consequently $C_{84a}\ge1.048048$.
\end{theorem}
\asourcefoot

The theorem concerns a sequence of sizes. The size of a point set
obtained from one field need not be close to the size obtained from the
next. In particular the theorem alone gives no such power bound for every
sufficiently large $n$.

\subsection{The real sum-product exponent}

For $A\subset\R$ finite, put
\[
 A+A=\{a+b:a,b\in A\},\quad AA=\{ab:a,b\in A\},\quad
 M(A)=\max\{|A+A|,|AA|\}.
\]
For $n\ge2$ define $m(n)=\min_{|A|=n}\log M(A)/\log n$. The minimum
exists since the possible values of $M(A)$ are integers between
$1$ and $n^2$. The real sum--product exponent of item 84b
in \cite{TaoB} is $C_{84b}=\liminf_{n\to\infty}m(n)$.

\begin{theorem}[84b]\label{th:sum}
For every positive integer $N$ there exists a finite
$A\subset\R_{>0}$ with $|A|\ge N$ such that
\begin{equation}\label{eq:exact}
 M(A)^{1000000}\le |A|^{1898969}.
\end{equation}
Consequently $C_{84b}\le1.898969$.
\end{theorem}
\bsourcefoot

In particular, for any $\beta>1.898969$ and $c_0>0$ the inequality
$M(A)\ge c_0 |A|^\beta$ fails on arbitrarily large sets of positive
reals. The sizes furnished by Theorem~\ref{th:sum} can have gaps.
Both operations are evaluated on the same set.

In Corollary~\ref{cor:difference} we use the symmetry under negation
to control differences as well as sums and products on a single set
of positive real algebraic integers.

\subsection{How the arguments fit together}
Theorem~\ref{th:family} supplies the fields for both exponents.
The planar proof uses $K$ and the relative involution, together with
a critical-line estimate for Dedekind zeta functions. The
sum-product proof takes only $F$, its signature, its discriminant
and its marked primes. In particular, it is independent of the
analytic estimate in Section~\ref{sec:final}.

\begin{center}\small
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Argument & Page\\ \midrule
\hyperref[sec:field]{The degree-eighteen construction and the arithmetic theorem} & \pageref{sec:field}\\
\hyperref[sec:group]{Two local relation spaces and their intersection} & \pageref{sec:group}\\
\hyperref[sec:ihara]{The connection to the Ihara constant over the binary field} & \pageref{sec:ihara}\\
\hyperref[sec:geometry]{Unit directions and the planar exponent} & \pageref{sec:geometry}\\
\hyperref[sec:real]{Signed orders, a common translate and the real exponent} & \pageref{sec:real}\\
\hyperref[sec:difference]{Simultaneous control of sums, differences and products} & \pageref{sec:difference}\\
\hyperref[sec:lean]{Lean declarations and reproducibility} & \pageref{sec:lean}\\
\bottomrule
\end{tabular*}
\end{center}

\renewcommand{\running}{The common arithmetic family}

\section{A family with two prescribed primes}\label{sec:field}

\subsection{The arithmetic problem behind the geometry}
Suppose $K/F$ is quadratic and a real embedding of $F$ extends to a
nonreal embedding $\iota$ of $K$. Write $c$ for the involution of $K/F$.
Then
\[
 \left|\iota\left(\frac{a}{c(a)}\right)\right|=1
 \qquad (a\in K^\times).
\]
This elementary identity explains the use of relative units. What
matters quantitatively is how often those directions connect two points
of the \emph{same} finite set. The density of the lattice, the number
of split primes and the number of real places of $F$ all enter this
count. We shall use a real place to draw the graph while forcing the
proportion of real places to tend to zero.

The number-field approach to the problem of Erd\H{o}s \cite{Erdos}
originates in \cite{Planar}, with an exposition in \cite{Alon} and an
explicit version in \cite{Sawin}. Naslund \cite{Naslund} used a tower
with a real quadratic base and gave the exponent $1.043171$.
Chen and Wang \cite[Corollary 1.5]{CW} obtained $1.0431722305539701$
along a sequence and a separate estimate for every sufficiently large
size. We use their weighted approach and build on Naslund's work on
local cycles. Our earlier formalization \cite{Octic} gave $1.04482417$
using a degree-eight base. The increase over that value is $0.00322383$.

\subsection{What makes the new family possible}
At the two primes above $2$, the residue degrees are $8$ and $10$.
Two other primes, each of norm $27$, are required to have residue
degree two in the extensions. Their contribution to the geometry
is large, but each of the two requirements imposes a relation. The
following three steps make room for both.
\begin{enumerate}
\item We impose different upper ramification bounds at the two dyadic
places. Relations among the resulting equations lower the dimension
of their span in the group algebra. The computation uses ordered
words through degree ten, including squares of commutators.
\item A global obstruction to lifting a quadratic character is
visible at either dyadic place. It produces a common subspace in the
two local spans. Six independent linear entries suffice to estimate
its dimension. Counting only five gives the wrong sign at our
parameters.
\item The geometry needs large conjugacy classes of complex
conjugation. A projection argument preserves four quadratic
relations when nine generators are reduced to five. This controls
the second graded piece of the quotient and allows a larger test
parameter in the group estimate.
\end{enumerate}

We give the field parameters explicitly.
The longer finite computations and the transfer lemmas are linked
at fixed revisions in \cite{PlanarLean,SP}. The numerical
tables illustrate individual steps in these proofs.

\subsection{The arithmetic theorem}

Use natural logarithms and write
$\rd(F)=|\disc F|^{1/[F:\Q]}$. Put
\begin{gather}
 z_8=\frac{3482793}{2097151},\qquad z_{10}=\frac{108713}{65535},\notag\\
 \ell=\frac{\log(874216632400287967)}{18}
       +\left(1+\frac{8z_8+10z_{10}}{18}+10^{-8}\right)\log 2 .
 \label{eq:cuts}
\end{gather}
In particular $\ell<4.13867079$ and $\exp(\ell)<62.7194$.

\begin{theorem}[Arithmetic family]\label{th:family}
There are quadratic extensions $K/F$ with $d=[F:\Q]\to\infty$,
unramified at all finite places, with the following properties.
\begin{enumerate}
\item $K$ is totally complex, $r_1(F)>0$ and $r_1(F)/d\to0$.
\item $\log\rd(F)=\log\rd(K)\le\ell$.
\item There are $d/18$ distinguished primes of $F$ of norm $729$
that split in $K$. All primes of $K$ have norm at least $3$.
\end{enumerate}
\end{theorem}

We use $K/F$ in Section~\ref{sec:geometry}. The real construction
in Section~\ref{sec:real} uses the lower field $F$ alone.

\subsection{The base field}\label{sec:base}
Let $A=\Q(\theta)$, $B=A(\eta)$, where
\begin{align*}
 H(X)&=X^9+2X^8+2X^7-2X^5-4X^4-4X^3-3X^2-2X-1,\qquad H(\theta)=0,\\
 m&=\theta+\theta^2-\theta^4,\qquad \eta^2-\eta+m=0 .
\end{align*}
Write $j$ for the involution of $B/A$. We record the base computations
with the corresponding proofs.
\begin{itemize}
\item \bt{DirectField}{Reduction modulo $23$} proves irreducibility
of $H$. The field $A$ has signature $(1,4)$, and the norm of
$1-4m$ is $-343$. Its sign at the unique real place makes $B$ totally
complex. The
\bt{DirectQuadratic}{quadratic calculation} and the
\bt{DirectDifferent}{different bound} give
$|\disc B|\le 343\cdot50485013^2=874216632400287967$.
\item The factors of $H$ modulo $2$ are
$X^4+X^3+1$ and $X^5+X^4+X^3+X^2+1$.
Both places are unramified and inert in $B/A$. Thus the two
\bt{DirectPlaces}{dyadic primes} of $B$ have norms $256$ and $1024$.
The two distinguished primes of $B$ are generated by
$\eta+\theta^4-\theta^2$ and its conjugate under $j$. They are
distinct, of norm $27$.
\item The \bt{DirectPID}{small-ideal calculations} for $A$ and
\bt{DirectOdd}{descent of ideal classes} show that $B$ has odd
class number. One way to see the role of descent is to start with a
class of order two. Its product with its conjugate is a norm class
from the principal ideal domain $\OO_A$, so the class is invariant.
The \bt{DirectLift}{unit norm calculation} gives an invariant
representative. For an invariant ideal $J$ with contraction $(b)$,
taking traces of $x$ and $\eta x$ for $x\in J$ gives
$(b)\subseteq J$ and $(2\eta-1)J\subseteq (b)$ in $\OO_B$.
The radical ideal $(2\eta-1)$ is prime. These inclusions force $J$
to be principal.
\end{itemize}

We specify the unit coordinates because the same coordinates must be
used at both places. For
\[
 s_i\in\{-1,\,-\theta-\theta^2-\theta^3,\,-\theta^2,\,
                -\theta^3-\theta^4+\theta^6\}
\]
in the displayed order, put $v_i=\eta+s_i$ for $1\le i\le4$.
The ordered units $u_0,\ldots,u_8$ are $-1$, the four norms
$v_i j(v_i)$, and the four $v_i$. The
\bt{DirectEleven}{square-class computation} gives nine independent
unit classes and two further classes from the dyadic valuations.
In particular the maximal pro-$2$ extension of $B$ unramified
outside the dyads has eleven independent quadratic characters,
and these exhaust the characters by odd class number and the
$S$-unit rank formula. Over $\F_2$, $j-1$ sends each $[v_i]$ to
its norm class. On the nine unit classes its rank is four.

\subsection{Finite stages suffice}\label{sec:stages}
At any requested depth we work with a finite Galois $2$-extension
$K/B$ stable under a lift $c$ of $j$ which is complex conjugation
at the chosen embedding. Let $G=\Gal(K/B)$. The imposed conditions are
as follows.
\begin{itemize}
\item Keep the nine unit square roots, so in particular $\sqrt{-1}\in K$.
Kill the squares of Frobenius elements at the two distinguished
primes. Each Frobenius has order \emph{exactly} two, since $27\equiv
3\pmod 4$ and it acts nontrivially on $\sqrt{-1}$.
\item Ramification over $B$ is confined to the two dyads. At the
place of degree $f=8,10$ the exponent of the different divided by
the ramification index is at most $1+z_f+10^{-8}$.
\end{itemize}
We will prove that $|\{g^{-1}cg:g\in G\}|$ can be made arbitrarily
large with these conditions. We do not require that the choices at
different depths form nested fields.

\begin{proof}[Deduction of Theorem~\ref{th:family} from the stages]
Set $F=K^{\langle c\rangle}$, so $d=9|G|$. The chosen embedding of $F$
is real. Exactly $2r_1(F)$ embeddings of $K$ intertwine $c$ with
complex conjugation, two above each real embedding of $F$.
Precomposition by $g$ gives the same count for $g^{-1}cg$.
The sets of embeddings for distinct involutions are disjoint by
injectivity. There are $2d$ embeddings in all, so
\[
 r_1(F)\,\card{\{g^{-1}cg:g\in G\}}\le d .
\]
The \bt{DirectLayers}{signature argument} thus gives both limits.

At an odd prime $c$ cannot be in inertia because it negates
$\sqrt{-1}$. At a dyad it acts nontrivially on the residue field
already in $B/A$. Thus $K/F$ is unramified at finite places, and the
\bt{DirectWildDifferent}{tower formula for the different} gives
\eqref{eq:cuts} as a bound for $\log\rd(K)=\log\rd(F)$. Each marked
prime has $|G|/2$ extensions to $K$, all of norm $27^2$.
Since $c$ exchanges the two families, they give $|G|/2=d/18$ split
primes in $F$. The minimum norm follows from the dyadic degrees in $B$.
See the \bt{DirectFibers}{prime count} and the
\bt{DirectCensus}{complete selection of split primes}.
\end{proof}

\renewcommand{\running}{Local relations in the degree-eighteen construction}

\section{Growth from two overlapping spaces of relations}\label{sec:group}
Write $k=\F_2$, $\alg=k[G]$ and let $\I$ be its augmentation ideal.
For the remainder of the group argument set
\[
 t=\frac{2091}{10000},\qquad h_i(G)=\dim_k\I^i/\I^{i+1},
 \qquad H_G=\sum_{i\ge0} h_i(G)t^i .
\]
The sum is finite since $G$ is a finite $2$-group. For $V=\alg^{12}$,
$W_i=(\I^i)^{12}$, and a $k$-subspace $U\subset V$, define
\begin{equation}\label{eq:cost}
 \cost(U)=\sum_{i\ge0}t^{i+1}
 \dim_k\frac{U\cap W_i}{U\cap W_{i+1}}
 =(1-t)\sum_{n\ge0}t^n\dim_k\frac{U+W_n}{W_n}.
\end{equation}
The second formula follows by summation. It gives monotonicity and
\begin{equation}\label{eq:sub}
 \cost(U+U')+\cost(U\cap U')\le\cost(U)+\cost(U'),
\end{equation}
since projecting the intersection can only give a subspace of the
intersection of the projections. We use a common ambient filtration
throughout. In particular any intersection we subtract must occur
in that filtration.

Take a generating list $g_1,\ldots,g_{12}$ for $G$ and use the boundary
$\partial(v)=\sum_i v_i(g_i-1)$. Since $\partial(W_i)=\I^{i+1}$,
the map of graded pieces in degree $i$ has rank $h_{i+1}(G)$, and its
kernel is the graded piece of $\ker\partial$. Summing gives
\begin{equation}\label{eq:mass}
 1=(1-12t)H_G+\cost(\ker\partial).
\end{equation}
See \bt{CycleBoundary}{the boundary identity} and
\bt{FilteredCosts}{the projected dimension formulas}. The list of
length twelve allows the eleven character coordinates of
Section~\ref{sec:base} and one spare coordinate. Three directions
will be redundant in the final group.

\begin{lemma}[Finite stage input]\label{le:stage}
For every $n$ there is a stage as in Section~\ref{sec:stages}, with
a generating list as above, subspaces $U_8,U_{10}\subset V$ and rows
$m_1,m_2,v\in W_1$ such that
\begin{align}
 \ker\partial&\subset U_8+U_{10}+\alg m_1+\alg m_2+W_n,\label{eq:cover}\\
 \cost(U_8)&\le(A_8+3t)H_G,\qquad \cost(U_{10})\le A_{10}H_G,\label{eq:prices}\\
 A_8&=0.37821252,\qquad A_{10}=0.47508473.\notag
\end{align}
Each $m_i$ is annihilated on the left by $g-1$ for some $g$ detected
by a character $G\to k$. The subspace $\alg v$ lies in $U_8\cap U_{10}$,
and six entries of $v$ are independent modulo $\I^2$.

There is also a nine-element generating list $s_i$ and a space of
symmetric $9\times9$ matrices $D$ over $k$ satisfying
\begin{equation}\label{eq:quadratic}
 \sum_{i,j}D_{ij}(s_i-1)(s_j-1)\in\I^3,
 \qquad \dim_k\langle\operatorname{diag}D\rangle\ge8 .
\end{equation}
Conjugation by $c$ acts on $\I/\I^2$ with fixed space of dimension at
most five.
\end{lemma}

This is the arithmetic input to the growth proof. Its
\bt{DirectPrice}{formal statement in terms of rows} and
\bt{CoinFiveStageData}{construction from local data} separate the
bounds needed at a finite stage from the choice of stage.
Sections~\ref{sec:common} and \ref{sec:local} give the construction.
The use of additional relations to restrict a tower follows
the strategy of \cite{HMR}. We first prove why these estimates suffice.

\subsection{One row counted twice}
For a character $\chi:G\to k$ use the derivation
$D_\chi(g)=\chi(g)g$ on the group algebra. It induces a derivation
of degree $-1$ on $\gr\alg$, acting by $\chi$ on the first graded
piece under $g\mapsto g-1$. All linear forms on this piece arise
in this way.

\begin{lemma}\label{le:shared}
If $v\in W_1$ has $r$ entries independent modulo $\I^2$, then
\[
 \cost(\alg v)\ge t^2\left(1-\left(\frac{t}{1+t}\right)^r\right)H_G .
\]
If $m\in W_1$ and $(g-1)m=0$ with $\chi(g)=1$, then
$\cost(\alg m)\le t^2 H_G/(1+t)$.
\end{lemma}
\begin{proof}
Write $x_1,\ldots,x_r$ for the independent linear entries.
Let $E_j(i)\subset\gr_i\alg$ consist of elements annihilating
$x_1,\ldots,x_j$ on the right. For $j<r$ choose a derivation $D$
dual to $x_{j+1}$ and vanishing on the first $j$ entries. For
$y\in E_{j+1}(i+1)$, the Leibniz rule gives
\[
 Dy\in E_j(i),\qquad (Dy)x_{j+1}=y .
\]
Thus $D$ injects $E_{j+1}(i+1)$ into $E_j(i)/E_{j+1}(i)$.
Since $E_{j+1}(0)=0$, the generating series for its dimensions is at
most $t/(1+t)$ times that for $E_j$. Iteration starts with $H_G$.
The image of right multiplication by the linear row in degree $i$
has dimension at least $h_i(G)-\dim E_r(i)$ and survives in degree
$i+1$ of $\alg v$. This gives the first bound.

For the second, put $x=g-1\bmod\I^2$. In $\gr\alg$, right
multiplication by $x$ and the derivation dual to $x$ satisfy
$R_xD+DR_x=1$. Modulo the image of $R_x$, the term $DR_x$ is
therefore surjective. If $a_i$ is the rank of $R_x$ from degree $i$
to $i+1$, then $h_i\le a_{i-1}+a_i$, with $a_{-1}=0$.
Consequently $\sum a_it^i\ge H_G/(1+t)$. The kernel of multiplication
by $m$ contains $\alg(g-1)$, whose weighted dimension in the algebra
is at least $t\sum a_it^i$. Passing to the quotient and observing the
degree shift of at least one for $m$ proves the claim.
\end{proof}

The distinction between the two estimates is useful. For an upper
bound, delaying the image of a row is harmless. For the lower bound
we used genuine nonzero leading entries. The corresponding proofs are
\bt{LeadingKernel}{the leading kernel argument},
\bt{KernelMass}{its weighted form} and
\bt{CommonRow}{the common row bound}.

Combining \eqref{eq:sub}--\eqref{eq:prices} and
Lemma~\ref{le:shared} gives
\begin{align}
 1&\le B(6)H_G+12t\sum_{i\ge n} h_i(G)t^i , \label{eq:tail}\\
 B(r)&=1-9t+\frac{2t^2}{1+t}+A_8+A_{10}
        -t^2\left(1-\left(\frac{t}{1+t}\right)^r\right).\label{eq:budget}
\end{align}
Here $3t$ cancels the extra three entries of the boundary. With the
upward roundings in \eqref{eq:prices}, $10^6 B(5)$ lies between
$4.10$ and $4.11$ while $10^6 B(6)$ lies between $-1.50$ and $-1.48$.
In particular the tail in \eqref{eq:tail}, including its factor $12t$,
is at least one.

\subsection{Why the conjugacy class must grow}\label{sec:orbit}
A large group alone would leave the signature uncontrolled. Suppose
that $c$ has at most $m$ conjugates under $G$, and let $N$ be the
intersection of $G$ with the subgroup generated by those conjugates.
Then $N$ is normal in $G$ and $|N|\le(m+1)^m$. Indeed, the alphabet
of conjugates is closed under conjugation by its own elements. In a
shortest word no letter occurs twice, since moving one occurrence
through the intervening word conjugates its letters and cancels the
two copies. Encoding words of length at most $m$ by padding proves
the bound. See \bt{Involutions}{the word argument} and
\bt{TwistedKernel}{the intersection with $G$}.

On $Q=G/N$ conjugation by $c$ is trivial, since $g^{-1}cgc\in N$.
The dimension of the coinvariants equals that of the invariants, so
$b=h_1(Q)\le5$. We claim that $h_2(Q)\le21$. This follows at once
from $h_2(Q)\le b^2$ if $b\le4$. For $b=5$ let $P:k^9\to k^5$
be the projection in first degree in the coordinates of
\eqref{eq:quadratic}. For symmetric matrices over $\F_2$,
\[
 \operatorname{diag}(PDP^{\mathsf T})=P\operatorname{diag}(D).
\]
The off-diagonal terms cancel in pairs. Hence at least $8-4=4$
independent relations survive in degree two, giving $h_2(Q)\le25-4$.
This \bt{CoinFiveRank}{rank argument} uses only the diagonal span.
In particular $21t^2=0.91817901<1$ even though $5t>1$.

Put $R=9600/2091$, so $R^2>21$ and $Rt=24/25$. The product bound
$h_{i+2}(Q)\le h_i(Q)h_2(Q)$ gives $h_i(Q)\le2R^i$. Moreover
\[
 h_i(G)\le |N|\sum_{j=0}^i h_j(Q)\le3|N|R^i .
\]
For the first inequality, filter $k[G]$ by inducing a composition
series of the regular $k[N]$-module. Each factor is $k[Q]$, since
the only simple $k[N]$-module is trivial. In the image filtration
modulo $\I^{i+1}$ each factor is a quotient of $k[Q]$ killed by the
$(i+1)$st augmentation power. This bounds even the sum through $i$.
Consequently
\[
 12t\sum_{i\ge n}h_i(G)t^i
 \le225(m+1)^m (24/25)^n.
\]
Given $m$, choose $n$ so the right side is less than one and then
take the stage of Lemma~\ref{le:stage}. This contradicts
\eqref{eq:tail}. The \bt{CoinFiveTail}{uniform tail estimate} thus
gives the required unbounded orbit and proves
Theorem~\ref{th:family} subject to the stage construction.

\subsection{The global relation and its local images}\label{sec:common}
Let $\Gamma$ be the Galois group of the maximal pro-$2$ extension of
$B$ unramified away from the two dyads. Use a minimal free pro-$2$
presentation $\mathcal F\to\Gamma$ with kernel $\mathcal N$, choosing
the generators dual to the eleven characters of Section~\ref{sec:base}.
The \bt{DirectGlobalRank}{global relation bound} gives
\begin{equation}\label{eq:one}
 \dim_k\operatorname{Hom}_{\rm cont}(\mathcal N,k)^{\mathcal F}
 =\dim_k H^2(\Gamma,k)\le1 .
\end{equation}
Here is the arithmetic reason for this bound. Odd class number lets
us prescribe any finite set of quadratic inertia characters at odd
primes. For each such prime one uses a generator of an odd power of
its ideal, and takes a product. This removes the obstruction to
injectivity in the inflation comparison with global Kummer
cohomology. The resulting classes have trivial local invariant away
from the two dyads, since an unramified local quotient has
$2$-cohomological dimension at most one. Each of the two remaining
Brauer invariants has two choices and their sum is zero.
The \bt{DirectOmit}{localization argument} and the
\bt{DirectEleven}{choice of presentation} justify applying this to
the global pro-$2$ quotient.

\subsubsection{Finding the same normal generator on both sides}
Let $z$ be the quadratic character of $u_5=\eta-1$. The extension of
$k$ by $k$ with product
\[
 (z,a)(z',a')=(z+z',a+a'+zz')
\]
is cyclic of order four. A lift of $z$ to this group exists on
$\mathcal F$. Its central coordinate on $\mathcal N$ is a conjugation
invariant homomorphism. To see that it detects a relation at each
dyad it suffices to obstruct a lift on the corresponding absolute
local Galois group.

A cyclic quartic lift of a nonsquare $u$ implies that $-1$ is a norm
from the quadratic extension generated by $\sqrt u$. Indeed, for a
generator $\tau$ of the quartic group, choose $w\ne0$ with
$\tau^2w=-w$. Then $w/\tau w$ lies in the quadratic field and has
norm $-1$. The norm equation would also be soluble for a square.
At either dyad write
\[
 u_i^{86955}=1+2a_i,\qquad d_i=\overline{a_i},\qquad
 86955=\operatorname{lcm}(255,1023).
\]
The exponent is odd. The \bt{DirectUnitEval}{reduction modulo four}
gives $\tr_{\F_{2^f}/k}d_5=1$ for $f=8,10$. Thus $T^2+T-d_5$ has
no residue root. If $x^2-(1+2a_5)b^2=-1$ in the completion, put
$w=x+1-b$, $M=\max(1,|b|)$, $P=a_5b^2+b-1$. Applying the residue
test to $a_5b$ when $|b|\le1$, and using dominance otherwise, gives
\[
 |P|=M^2,\qquad w^2=2\big(P+w(1-b)\big).
\]
The case $|w|\ge M$ implies $|w|^2\le |2||w|^2$. In the other case
$|w|^2=|2|M^2$ contradicts parity of the valuation, since $2$ is a
uniformizer. This proves the \bt{DirectObstruction}{local obstruction}
without requiring integral solutions.

Fix either dyad and a finite local $2$-quotient $D$. Choose a free
word model for the simultaneous image of the local Galois group in
$\Gamma\times D$ and lift its global generators to $\mathcal F$.
If the preceding central coordinate vanished on all words killed by
both projections, the order-four lift would factor through this
simultaneous image. Pulling back to the local Galois group would
contradict the obstruction. Hence there is a word killed by both
projections whose lift $r\in\mathcal N$ has central coordinate one.
By \eqref{eq:one} it normally generates $\mathcal N$. This works
separately at the two places, with potentially different words.

In a finite quotient of $\Gamma$, write $\nabla$ for the Fox
derivative, characterized by basis values on free generators and
$\nabla(xy)=\nabla x+\bar x\nabla y$, where $\bar x$ is the image of
$x$ in the group. On $\mathcal N$ it is additive and sends conjugation
to left translation. Consequently each of the two local spans of
derivatives contains the derivatives of \emph{every} element of
$\mathcal N$. This holds also after deleting the two valuation
coordinates. In particular we can choose the projected derivative of
the first word for $v$ in Lemma~\ref{le:stage}. This is the
\bt{CoinFiveStageRows}{common submodule argument}. Equality of the
quadratic terms alone would give no such inclusion for full rows.

\subsubsection{A finite-field explanation of the rank}
In the residue field of degree $f$ use the basis
$1,\theta,\ldots,\theta^{f/2-1},\eta,\eta\theta,\ldots,
\eta\theta^{f/2-1}$, with bars suppressed. Encode the coefficients
as bits, the constant coefficient first and least significant.
Reduction of the nine units above gives
\[
\begin{array}{c|rrrrrrrrr}
 f\backslash i&0&1&2&3&4&5&6&7&8\\ \hline
 8&1&8&3&9&5&137&57&156&80\\
 10&1&8&13&14&19&268&446&452&608
\end{array}
\]
For verification, compute the odd powers in
$(\Z/4)[X,Y]/(H,Y^2-Y+m)$, subtract one, divide the coefficients
by two, then reduce $X$ by the corresponding factor of $H$ modulo
two. The \bt{CoinFiveTable}{first row} has binary rank eight.

The degree-two part of the local construction below gives the forms
\begin{equation}\label{eq:forms}
 D(\lambda)_{ij}=\lambda(d_i d_j),
 \qquad \lambda:\F_{2^f}\longrightarrow k\quad\text{linear}.
\end{equation}
For $f=8$ these give relations as in \eqref{eq:quadratic}. Indeed the
linear readings of the local letters are the successive Frobenius
transforms of the digits, and the initial local square relations give
their tensor squares. Taking coefficient functionals gives
\eqref{eq:forms}. As squaring is a bijection on the residue field,
the diagonal span has rank eight. The
\bt{CoinFiveArithmetic}{calculation with actual generators} allows a
common Frobenius shift of the residue embedding.

Read the nine entries of the common derivative on the nine surviving
characters. The \bt{CoinFiveSquareWitness}{square calculation} puts
this binary matrix in the scalar-extended span of the same Frobenius
squares at $f=8$. It descends to a matrix of the form
\eqref{eq:forms}. In detail, a linear combination of the transforms
of $d_id_j$ is an additive function of $d_id_j$ with values in the
coefficient extension. Compose with a $k$-linear functional taking
$1$ to $1$ to retain all binary values. Its $(5,5)$ entry is one by
the \bt{CoinFiveDiagonalFox}{central-coordinate identity}.

This gives a short rank test. For any nonzero $\lambda$ the pairing
$(x,y)\mapsto\lambda(xy)$ on a field is nondegenerate, since
multiplication by $x\ne0$ is onto. The nine digits span the whole
field at $f=8$, so this matrix has rank eight. In particular columns
$1,\ldots,6$ are independent, as their six digits are independent.
The formal proof uses just these six columns. Its
\bt{DirectPairTest}{63 product identities} express $d_5^2$ as each
nonempty sum of these six digits times a sum of the nine digits.
Applying $\lambda$ excludes a dependence.
See also \bt{DirectPairDescend}{descent of the functional} and
\bt{DirectPairDual}{passage to the graded columns}.

As an independent check on the alignment, list the $2^f$ choices of
$\lambda$ by taking the binary dot product with each possible bit
vector. The two lists of matrices intersect in zero and one other
matrix, whose rows in the same bit convention are
\[
 (480,288,448,192,352,371,381,397,503).
\]
Interchanging the labels $5,6$ at just the second prime leaves only
zero in the intersection. This finite calculation illustrates the
role of the global coordinates. The normal-generation proof above is
what transports the relation to all degrees.

\subsection{Local relations with prescribed ramification}\label{sec:local}
The remaining issue in Lemma~\ref{le:stage} is to impose enough
local equations for the discriminant bound while spending at most
\eqref{eq:prices} on their derivatives. We give the local construction
and the counting procedure here. The main formal inputs are
\bt{CyclingEnd}{the two local existence theorems} and
\bt{CoinFiveAssembly}{their assembly at a global stage}.
They make the following choices in this order.

\subsubsection{A series with controlled poles}
Fix $f=8$ or $10$ and $z=z_f$. Work in a filtered associative algebra
in characteristic two with zero filtration piece in degree $L+1$.
Take letters $x_i$ of positive degree. Form a series $P(s)=\sum p_b s^b$
with $p_0=1$ and put, for $a>0$,
\[
 q_{a,b}=[u^a s^b]\ P((1+u)s)P(s)^{-1}.
\]
Prescribe $p_{2^i}=x_i$. For other positive $b$ choose $p_b$ so that
$q_{2^{v_2(b)},b}=0$. The \bt{Canonical}{recursion} is triangular,
since in characteristic two
\[
 q_{a,b}=\binom ba p_b+\sum_{i=1}^{b-1}q_{a,i}p_{b-i}
\]
and the binomial coefficient is odd at the lowest set bit of $b$.
The order of multiplication is essential. Let $\wt(m)$ be the number
of ones in the binary expansion of $m$. For every shift of the
alphabet impose
\begin{align}
 q_{2^{L+j},\,2^L m}&=0 \quad\text{for } (j,m)=(0,2)
 \quad\text{and for} \notag\\[-2pt]
 &j\ge1,\qquad m\ \text{odd},\qquad
 2^j z<m\le(2^j+1)z,\qquad \wt(m)\le L .\label{eq:labels}
\end{align}
The first equation starts in degree two. The rest start in degree
at least $\wt(m)$, by subadditivity of binary digit sum under addition
in the recursion. The first equation is exceptional because $\wt(2)=1$.
See \bt{RelationLabels}{the degree bounds}.

We recall two consequences of \eqref{eq:labels}.
\begin{enumerate}
\item The \bt{Anchors}{shift and divisibility argument} gives
$q_{a,b}=0$ for $b>za$ when $b$ is sufficiently divisible by two.
For arbitrary $b$ one gets $q_{a,b}=0$ for $b>za+C_L$, with $C_L$
independent of $a$. In the latter step, if $b$ has low $2$-adic
valuation, apply the recursion at its lowest set bit. Nonlinear
terms gain a filtration step, so doubling the previous allowance
and adding a constant at each step suffices.
See \bt{PoleOrder}{the uniform additive bound}.
\item The ratio of $P(s)$ to the series with the alphabet advanced
by one and $s$ replaced by $s^2$ is a polynomial with constant
coefficient one and linear coefficient $x_0$. The proof first treats
sufficiently divisible indices by shifting the recursion and then
uses the same lowest-bit induction
(\bt{Polynomial}{polynomial transition}).
\end{enumerate}

\subsubsection{From a finite alphabet to a local Galois quotient}
Use a period $N=f2^r$ with $2^r>L$. Shifting by $f$ letters is
implemented by conjugation by an unramified generator $u_0$ of order
dividing $2^r$, with $u_0x_{i+f}=x_i u_0$. Thus only $f$ shifts need be
counted per equation. We use the
\bt{CyclingRing}{presented algebra} truncated at the desired degree,
including $u_0-1$ as a positive-degree generator.

Here are the ingredients of the
\bt{CyclingRealize}{finite realization theorem}. Over
$\F_{2^f}((T))$ put $s=1/T$. The polynomial transitions over a full
period give separable algebraic coordinates for $P$. Take the field
generated by their values, their conjugates and the constants of
degree $N$ over $k$. This is a $2$-extension. After fixing the constants,
successive squarings fix the successive filtered coordinates.
For the solution matrix $Y$ the ratios $b(\sigma)=Y^{-1}\sigma(Y)$
satisfy the cocycle law. If $\sigma$ acts by the $2^f$-Frobenius to
the power $n(\sigma)$ on constants, the shift rule compensates for
this action, giving a representation $b(\sigma)u_0^{n(\sigma)}$.
The \bt{CyclingCross}{crossed identity} makes its kernel stable
also under the action from the smaller residue field of degree
$f/2$. In first degree the translations of the Artin--Schreier
coordinate supply the Frobenius readings. Their linear independence
follows from the fact that an additive polynomial of degree less than
$2^f$ vanishing on the residue field is zero.

For clarity, the ramification step uses the slope of the Taylor bound.
Translate $T$ to $T/(1+u)$ and extend the translation by separability.
If $e$ is the ramification index and $v(T)=e$, use the weight
$\min_i(v(a_i)+ezi)$ of a series $\sum a_i u^i$. The additive
allowance $C_L$ suffices for boundedness below on the generators.
Multiplicativity of the weight extends this to the field.
Applying it to the translated equation of an integral generator $y$
and comparing the constant and linear terms of each conjugate factor
gives, for $\sigma\ne1$ and $i(\tau)=v(\tau y-y)$,
\[
 \sum_{\tau\ne1} i(\tau)+i(\sigma)\le e(1+z).
\]
In the ramified case this bounds the last upper break by $z$ via
the Herbrand sum. The unramified case needs no estimate.
See \bt{RamifiedImage}{the Taylor argument} and
\bt{TransportBreak}{the upper break theorem}.

For the passage to mixed characteristic, the
\bt{TransportPole}{comparison above an eighth root of a uniformizer}
identifies the truncated valuation rings and tracks the translations
of one pole. The \bt{TransportHalve}{successive quadratic descents}
keep a single residue-field identification. This matters because
the restrictions of the unit characters must read the actual $d_i$
of Section~\ref{sec:common}. The
\bt{TransportAssemble}{assembled comparison} supplies a finite
quotient at the dyad, stable over the subfield of residue degree
$f/2$, preserving the nine signs. The
\bt{TransportThrough}{upper bound for its quotients} gives the
different bound of Section~\ref{sec:stages}, including the allowance
$10^{-8}$. This comparison is applied only to finite realizations.

\subsubsection{Why two precisions are needed}
A relation in a quotient algebra need not describe the full kernel
of a map on groups. To bridge this gap, let $\pi_m$ denote the
representation at precision $m$ in one large realization and put
$N_m=\ker\pi_m$. These kernels decrease. The
\bt{CyclingTensor}{tensor product identity} expresses products of
two scalar readings at precision $m$ as readings at precision $2m$.
To obtain the identity, combine the two commuting copies of the
alphabet. The series for the combined alphabet differs from the
product by a \bt{FusionPolynomial}{polynomial factor}. At sufficiently
divisible indices one first proves agreement by shifting. The
lowest-bit recursion makes the remaining discrepancy polynomial.
It cancels when taking the ratio of two solutions over the same
parameter. An identity of linear terms alone would not give the
tensor product assertion.

Write $U$ for the small image at precision $m$. Products of scalar
functions separating its points span every function on $U$ by
interpolation. Thus precision $m'\ge m2^{|U|}$ suffices to read the
basis elements of the group algebra of $U$. To arrange for this to
apply to the same global stage, fix a depth and take the quotient
by the closed iterated square subgroup at that depth. The size of
the resulting quotient of a group on a bounded number of generators
is bounded by the Schreier formula, independently of the realization.
The order of $U$ too has a bound depending only on $m$ and the fixed
alphabet size at first degree. Iterate a precision increase large
enough for the interpolation and for $m'\ge|U|$. The descending
images of the kernels in the bounded depth quotient must agree at
two consecutive choices. The
\bt{CoinFiveCoverSelect}{selection lemma} gives such $m,m'$.
Consequently killing $N_{m'}$ also kills $N_m$ at the chosen depth.

One imposes $N_{m'}$ and estimates the derivatives in the smaller
group algebra. The \bt{CoinFiveLocalCalibrate}{change of generators}
uses the inverse first-degree matrix on the local generators. Modulo
the left span of the derivatives of \eqref{eq:labels}, the resulting
Fox cocycle descends at the large precision and vanishes on
$N_{m'}$. This is the \bt{CyclingStage}{local stage argument}.
The resulting cost divided by Hilbert mass can only decrease under
transport to the global group. The
\bt{DiagonalCost}{filtered diagonal lemma} proves this even for a
homomorphism with nontrivial kernel and proper image, by comparing
the two filtrations on the product of the groups before projecting.

\subsubsection{Counting the local derivative spaces}\label{sec:localcount}
Without using any dependencies among the local equations, their cost
per unit of Hilbert mass is bounded by
\begin{equation}\label{eq:raw}
 f\left(t^2+\sum_{j\ge1}\ 
  \sum_{\substack{2^jz<m\le(2^j+1)z\\m\ {\rm odd}}}t^{\wt(m)}\right).
\end{equation}
Taking a derivative lowers degree by one and the shift in
\eqref{eq:cost} restores it. Since $z<2$, there is at most one
eligible odd integer per $j$. The
\bt{DirectCuts}{periodic sum} has the following particularly simple
description. In the two cases write $z=a/(2^P-1)$ and list the
weights of the nonempty positions for $1\le j\le P$.
\[
 \begin{array}{c|rr|l}
 f&P&\text{increase per period}&\text{weights in the first period}\\ \hline
 8&21&9&3,4,5,5,6,6,7,7,8,9,10,11\\
 10&16&7&3,4,5,5,5,6,7,8,9
 \end{array}
\]
Thus one sums the listed monomials and divides by $1-t^9$ or $1-t^7$.
This charges even the equations too deep to survive truncation.

For the improvement to \eqref{eq:raw}, consider a relation $R$ with
leading word $x^2$. In the free algebra $xR+Rx$ has no cubic part.
After differentiation at a representation satisfying $R=0$, the
second summand contributes zero and the first contributes
$x\nabla R$. This moves one family of products to a higher degree.
In general there are other terms of the same degree and one needs a
triangular elimination. We give details of how the count is certified
so that the small margin in \eqref{eq:budget} can be checked.

\begin{enumerate}
\item For the \bt{DirectRawValue}{15 templates} used at the two
places, generate the ordered word coefficients by the recurrence for
$q_{a,b}$. The \bt{DirectBook}{141 identities} are sums of products
$uRv$ with specified leading terms. Each identity is verified by
expanding in ordered words and cancelling equal words in pairs up to
its indicated cutoff, at most degree ten inclusive. The indices are
kept before imposing periodicity. By the
\bt{DirectDifferential}{Fox product rule}, any term with a nonempty
suffix $v$ then drops out. The leading words can be translated in
the graded algebra even though arbitrary higher terms need not be
periodic in this form.
\item Use an ordered restricted Poincar\'e--Birkhoff--Witt basis
of the graded group algebra. The
\bt{DirectSymbols}{distinguished factors} have indices $0$ through
$54$. They consist of seven consecutive letters, their $21$
brackets, $13$ cubic and $14$ quartic directions. The last group
includes $[x_1,x_3]^2$ and $[x_2,x_4]^2$ at indices $52,53$.
For example the alternating word in the square of a bracket
distinguishes it from the other selected expansions.
The \bt{DirectQuartic}{quartic tests} check persistence against
translated relations. The \bt{DirectRanks}{rank tests} permit
extension to ordered bases for each rotation.
\item A table entry $(i,r,b,\mathcal M)$ describes the $r$th
degree increase for the equation in position $i$ of initial degree
$b$. It applies when the subset of basis factors contains at least
one member of the list $\mathcal M$. The
\bt{DirectCertified}{elimination proof} verifies the leading
products, their order, and the extension to all such supersets.
An increase at a later step counts just one further degree.
\end{enumerate}

For a direct numerical reproduction, give factor $j$ degree $w_j$,
equal to $1,2,3,4$ on the four ranges above. Select it independently
with probability $t^{w_j}/(1+t^{w_j})$. These probabilities simply
normalize the factors of the basis generating function.
Let $p(\mathcal M)$ be the probability of containing some listed
subset. It is zero for an empty list and one if the list contains
the empty subset. For any index $j$ occurring in the list,
\[
 p(\mathcal M)=\frac{p(\{A\in\mathcal M:j\notin A\})+
 t^{w_j}p(\{A\setminus\{j\}:A\in\mathcal M\})}{1+t^{w_j}}.
\]
For each entry subtract $f(1-t)t^{b+r-1}p(\mathcal M)$ from
\eqref{eq:raw}. For example $(0,1,2,\{\{1\}\})$ saves
$f(1-t)t^3/(1+t)$. The union probability avoids deducting the same
degree increase twice. The
\bt{DirectTable8}{degree-eight table} and
\bt{DirectTable10}{degree-ten table} have respectively $164$ and $174$
listed subsets in total. The resulting bounds, displayed to nine
places except for the final upward roundings, are
\[
 \begin{array}{c|rrrr}
 f&\text{initial}&\text{subtracted}&\text{remaining}& A_f\\\hline
 8&0.446265155&0.068052642&0.378212514&0.37821252\\
 10&0.560818295&0.085733567&0.475084728&0.47508473
 \end{array}
\]

\begin{table}[t]
\centering
\begin{tabular}{@{}lr@{}}
\toprule
Change in the count at fixed $t,z_8,z_{10}$ & $10^6 B$\\\midrule
All listed savings and six columns & $-1.4973$\\
Only five columns & $+4.0964$\\
Omit entries with $b=8$ & $+7.5001$\\
Omit subsets containing index $52$ or $53$ & $+27.2754$\\
Omit subsets containing any quartic factor & $+244.0191$\\
\bottomrule
\end{tabular}
\caption{Sensitivity of the group inequality. Each row changes one
feature of the first row. We use the unrounded local sums in
\eqref{eq:budget}. These comparisons concern this particular count
and impose no obstruction to a different construction.}\label{tab:group}
\end{table}

\begin{proof}[Completion of the proof of Lemma~\ref{le:stage}]
Choose both local kernels at the requested depth, take the quotient
by their global images and the two Frobenius squares, and pass to
a sufficiently deep closed iterated square quotient. All the local
relations preserve the nine signs. The two odd-valuation directions
can be chosen from the respective kernels
(\bt{MarkStagePivot}{choice of pivots}). Thus the nine unit characters
form a basis, with the action computed in Section~\ref{sec:base}.
Stability of the local kernels and interchange of the marked primes
give stability under $c$. The
\bt{CoinFiveCoverGlobal}{global derivative calculation} covers the
kernel of the boundary modulo $W_n$. Indeed, derivatives of defining
relations span the cycles, and repeated squaring makes the extra
relations at the chosen depth have derivative in $W_n$.
Restoring the two omitted entries and the spare entry costs at most
$3tH_G$ by \bt{DirectPush}{the coordinate projection bound}.

For a Frobenius word $x$ of image $g$ we have
$\nabla(x^2)=(g-1)\nabla x$ in characteristic two. Since $g^2=1$,
this row lies in $W_1$ and is killed by $g-1$. The character of
$-1$ detects $g$. Section~\ref{sec:common} supplies the common row
and \eqref{eq:quadratic}, and the preceding computation proves the
remaining cost estimates. This proves the lemma and completes the
construction of the fields.
\end{proof}

\subsection{A related tower problem over finite fields}\label{sec:ihara}
The local calculation also suggests a question about towers of
curves. For a finite $2$-group $P$ generated by $d$ elements,
the boundary identity \eqref{eq:mass} says that all its cycles
together have cost $(dt-1+1/H_P)H_P$. Here the letter $d$ counts
generators. For any homomorphism $P\to G$ of finite $2$-groups,
let $U$ be the span over $\F_2[G]$ of their images. The
\asrc{UnitDistance/BinaryTower/DiagonalCost.lean\#L25}{normalized comparison}
in \cite{PlanarLean} and the
\asrc{UnitDistance/BinaryTower/DiagonalCost.lean\#L71}{filtered substitution bound}
give
\[
 \frac{\cost(U)}{H_G}\le dt-1+\frac1{H_P}.
\]
In particular a local group need not embed in the global quotient
for its Hilbert polynomial to be useful. This is important when
one prescribes a finite extension at a place but can only guarantee
that the completions upstairs lie inside it.

For the binary Ihara constant
\href{https://teorth.github.io/optimizationproblems/constants/33a.html}{(problem 33a)},
one seeks curves over $\F_2$ with many rational points per unit
of genus. For instance, take covers of a curve of genus $g>1$ in
which $m>0$ rational places split completely. If ramification is
confined to $S$ and the different exponent divided by ramification
index at each $v\in S$ is at most $d_v$, Riemann--Hurwitz gives
\[
 \#Y(\F_2)\ge mN,\qquad
 N(g-1)\le g(Y)-1\le N\left(g-1+\tfrac12\sum_{v\in S}d_v\deg v\right)
\]
for a geometric Galois cover $Y$ of degree $N$. To make $N$ unbounded
one needs to control the cost of the local constraints on the tower.
Ma, Xing and Xing \cite{MXX} use the Zassenhaus filtration in this
problem. Our companion study \emph{Filtered local relations and Ihara constants}
investigates the contribution of the whole local cycle space.
A Lean proof that the binary Ihara constant is at least $16382/45843$
is \href{https://github.com/spiderduckpig/binary-ihara/blob/7e4ddc8ab6fab79b7819471c993e946e16a5ea4d/Solution.lean#L10-L12}{public at a fixed revision}.
The passage to curves
uses new global fields and enters neither exponent in this paper.

\renewcommand{\running}{Planar unit distances}

\section{Converting the fields into point sets}\label{sec:geometry}
Set
\[
 \alpha=1.048048,\qquad \delta=\alpha-1,\qquad
 p=2/\alpha,\qquad \sigma=r_2(F)/d,\qquad
 \rho=\frac{\operatorname*{res}_{s=1}\zeta_K(s)}
              {\operatorname*{res}_{s=1}\zeta_F(s)} .
\]
We have $\sigma\to1/2$. Use a pair of conjugate primes of $K$ for
each prime of $F$ of norm $Q\le7000^2$ that splits in $K$. Denote the
set of these pairs by $S$. The weight on a pair can depend on whether
it is one of the $d/18$ distinguished pairs.

\subsection{The archimedean profile}
A real place of $F$ contributes one complex coordinate with Gaussian
$g_0(z)=\exp(-|z|^2/1000)$. Write $J_0$ for the logarithm of its
overlap at displacement one minus $\alpha\log\int_{\C}g_0^p$.
A complex place of $F$ contributes two complex coordinates. A relative
norm-one direction has moduli $e^h,e^{-h}$ on these, so use
\begin{equation}\label{eq:pair}
 J=\log\int_{\R}\int_{\C^2}g(z,w)g(z+e^h,w+e^{-h})\,dz\,dw\,dh
      -\alpha\log\int_{\C^2}g^p .
\end{equation}
The measures on complex coordinates are area measures. Put
$a=1/11025$, $s=23/20$, $t_z=(1+a|z|^2)^{-1}$ and take
\[
 g(z,w)=(t_z t_w)^s P(\sqrt{t_z},\sqrt{t_w}),\qquad
 P(x,y)=\sum_{i,j=0}^3 c_{ij}
 \binom3i x^i(1-x)^{3-i}\binom3j y^j(1-y)^{3-j}.
\]
The \bt{ProfileDirect/Witness}{coefficients} are
\[
 10^5(c_{ij})=
 \begin{pmatrix}
 100000&269025&369595&886893\\
 269025&422093&580584&980599\\
 369595&580584&757695&1028684\\
 886893&980599&1028684&1176686
 \end{pmatrix}.
\]
Let $O$ be the first integral in \eqref{eq:pair} divided by
$(\pi/a)^2$ and let $M$ be the second integral multiplied by
$q_0^2/(\pi/a)^2$, where $q_0=sp-1$. Polar coordinates give
\[
 M=q_0^2\int_0^1\int_0^1 (xy)^{q_0-1}
           P(\sqrt x,\sqrt y)^p\,dx\,dy.
\]
The \bt{ProfileDirect/Numerics/PairMassData}{mass calculation}
encloses the integrand after removing the power weight on a
$15\times15$ grid, using Taylor bounds and rational enclosures of
the power integrals. The
\bt{ProfileDirect/Overlap/CoarseLower}{overlap calculation}
expands the polynomial first and bounds the leading convolution
integrals and the signed remainder separately. The resulting bounds
are $M\le67.243445901$ and $O\ge527.059373$. Thus
\begin{equation}\label{eq:J}
 J=\log O+2\alpha\log q_0-2\delta\log(11025\pi)
                  -\alpha\log M\ge1.2249669172 .
\end{equation}
The \bt{DirectGeometry}{integral comparison} checks the
normalizations on the literal integrals.

\subsection{Why the norm-729 pairs carry side weights}
At a pair of norm $Q$ write $w$ for its integer width. On a
$Q\times Q$ residue array give the origin weight one, the nonzero
points on the axes weight $x$, and the remaining points weight $y$.
For $r=Q-1$ and $k=w+1$ the local $p$-mass, energy and contribution
are respectively
\begin{align}
 M_Q&=1+2rx^p+r^2y^p,\notag\\
 E_Q&=k+4x+2(kr+r-1)x^2+4rxy+
                 \big(kr^2+2r(r-1)\big)y^2,\label{eq:finite}\\
 V_Q&=\log E_Q-\alpha\log M_Q-\delta w\log Q.\notag
\end{align}
Indeed $k$ times the sum of squares accounts for the central shifts.
A shift by a nonzero residue in one coordinate contributes
$2x+(r-1)x^2+r(2xy+(r-1)y^2)$, and there are two coordinates.
See \geom{Balls}{the local count}.

The following nonpositive term will pay for selected Euler factors.
Put $c(Q)=\log Q/(\sqrt Q-1)$ and
\[
 L_Q=\begin{cases}
 \log(1-1/Q)& Q\le1300^2,\\
 -\max(0,1/(Q-1)-c(Q)/123950)&1300^2<Q\le7000^2.
 \end{cases}
\]
The choices of parameters are
\[
\begin{array}{lccc}
 & w&x&y\\\hline
 \text{distinguished pairs}&2&766/10^6&3/10^7\\
 \text{other pairs through }1300^2&1&0&0\\
 \text{remaining pairs through }7000^2&0&2/(5Q)&0 .
\end{array}
\]
For a distinguished pair,
$(V_{729}+L_{729})/18>0.025790931$. For every other selected pair
$V_Q+L_Q\ge0$. In the middle range the test is just
$\log 2-\delta\log Q+\log(1-1/Q)\ge0$, whose minimum is at an endpoint
of $[3,1300^2]$. In the last range the linear term $4x$ in the
energy allows part of the Euler contribution to be paid even at
width zero. See the \bt{ShellZero}{large-norm inequality} and
\bt{DirectMarked}{the three ranges}. Altogether
\begin{equation}\label{eq:marks}
 \frac1d\sum_S(V_Q+L_Q)>0.025790931,\qquad
 \frac1d\sum_S w\log Q\ge\frac{2\log729}{18}.
\end{equation}

\subsection{The weighted counting step}
For the fields of Theorem~\ref{th:family} and the profiles just given
the \geom{SIntegerWitnessGraph}{weighted graph theorem} gives, for
all sufficiently large $d$, a finite planar set $U$ with
\begin{align}
 \frac{e(U)}{|U|^\alpha}
 &\ge 2^{-3-\delta}\exp(d\,\mathcal R), \label{eq:graph}\\
 \mathcal R
 &=\frac{\sum_S V_Q-\log\rho}{d}
   -\left(\tfrac12-\delta\right)\log\rd(F)
   +(1-\delta)\log 2\notag\\
 &\hspace{1cm}+(1-\sigma)\log\pi+(1-2\sigma)J_0+\sigma J-4\eps,
                  \qquad \eps=10^{-10}.\notag
\end{align}
We describe the passage from the integrals to this statement, which
uses the method of \cite[Section 5]{CW}. Multiply the local profiles
over the archimedean coordinates and the selected prime pairs. The
threshold set where this product is at least $e^{-T}$ has volume at
most $e^{pT}$ times the product of the $p$-masses. For the overlap,
use the probability law proportional to the product of the two
endpoint profiles, with the direction integrated as in
\eqref{eq:pair}. The negative logarithms at the two endpoints have
the same mean and variance $O(d)$. The latter assertion uses the
\geom{SIntegerWitnessConcentration}{product variance estimate} and
the bound on the number of selected primes over each rational prime.
Taking $T$ equal to the mean plus $\eps d$ retains both endpoints
within $\eps d$ of the mean on a set of probability at least one
half for sufficiently large $d$. Removing the weights there costs
at most the exponential loss in \eqref{eq:graph}, since $p\alpha=2$.

The finite coordinates are realized by ideal congruences. For the
lattice count the second inequality in \eqref{eq:marks} gives the
\geom{SIntegerWitnessPeriodSeparation}{required separation} in
the dual lattice. Averaging over translates and relative unit
directions gives a finite set in one embedding of $K$ over a real
place of $F$. The embedding is injective, and the relative norm
condition makes each counted displacement a unit vector. The
arithmetic factors are the covolume $2^{-d}\sqrt{|\disc K|}$
raised to $\delta$ and the relative unit mass
\[
 \frac{2^{d-1}\pi^{r_1(F)+r_2(F)}}{\sqrt{|\disc F|}\,\rho}.
\]
Since $|\disc K|=|\disc F|^2$, their logarithms give exactly the
discriminant, residue and archimedean constants in \eqref{eq:graph},
with a factor $1/2$ outside the exponential. The
\geom{RelativeArithmeticAmplitude}{normalization proof} incorporates
the remaining factor $2^{-2-\delta}$ for the finite counting step
with unordered pairs.

\subsection{The residue term and the final margin}\label{sec:final}
The field construction by itself does not give the necessary upper
bound on $\rho$. Here we use the critical-line theorem for Dedekind
zeta functions \cite{ERH}. The \bt{CriticalLine}{local copy of the
argument} supplies this statement for both $K$ and $F$ in the
formal proof.

For a number field $E$ put $Z_E(s)=\log\zeta_E(s)/[E:\Q]$ for real
$s>1$. The \bt{MarkShift}{uniform shift estimate} under the root
discriminant bound gives a single $s>1$ such that eventually
\begin{equation}\label{eq:shift}
 \frac{\log\rho}{d}\le 2Z_K(s)-Z_F(s)+10^{-8}.
\end{equation}
The archimedean errors are uniform in the field as $s\downarrow1$.
With $s$ then fixed, the pole terms divided by the degree tend to
zero. Fixing $s$ in this order also permits passage to the limit in
the absolutely convergent Euler products.

Write $e_s(q)=-\log(1-q^{-s})$, and define
\[
 b_s(q)=\begin{cases}
 e_s(q)&q\le1300^2,\\
 \min(e_s(q),-L_q)&1300^2<q\le7000^2,\\
 0&q>7000^2.
 \end{cases}
 \qquad
 D_K(s)=\frac1{2d}\sum_{\mathfrak P\subset\OO_K} b_s(\Norm\mathfrak P),
\]
where the sum runs over nonzero prime ideals. Then
$0\le e_s(q)-b_s(q)\le c(q)/123950$. Indeed
$e_s(q)\le1/(q-1)$, and
$(7000+1)\log(7000^2)>123950$ takes care of the last range.

Pass along any subsequence on which the counts of primes of each
norm $q$ divided by $2d$ converge to $\beta_q$. Such a further
subsequence can always be extracted by a diagonal argument.
The \asrc{UnitDistance/Octic/Critical/Budget.lean}{Gaussian explicit
formula estimate} in the normalization of \cite{TV} gives
\[
 \sum_{q\ge2}\beta_q c(q)\le
       \frac{\ell-\gamma-\log(8\pi)}2,
\]
where $\gamma$ is Euler's constant. Thus the limit of $Z_K(s)-D_K(s)$
is at most $(\ell-\gamma-\log(8\pi))/(2\cdot123950)<1.37\cdot10^{-6}$,
using just $\gamma>0.5754$. This strict bound therefore holds
eventually in the original sequence
(\bt{DirectDebit}{the truncated Euler calculation}).

The reason for selecting all the small \emph{split} primes is the
inequality
\begin{equation}\label{eq:split}
 2Z_K(s)-Z_F(s)+\frac1d\sum_S L_Q\le Z_K(s)-D_K(s).
\end{equation}
Multiply by $2d$ and compare above a prime of $F$ of norm $q$.
When it splits, the two equal terms from $K$ cancel the two from
$F$ in the difference, and $b_s(q)\le-L_q$ at selected pairs.
At larger split primes $b_s(q)=0$. For an inert prime we need
$e_s(q^2)+b_s(q^2)\le2e_s(q)$, which follows by monotonicity.
There are no ramified finite primes. This proves \eqref{eq:split}
without an assumption on the frequency of inert primes. See
\bt{DirectEuler}{the comparison by fibers} and
\bt{DirectPair}{the bound for the selected pairs}.

\begin{proof}[Proof of Theorem~\ref{th:planar}]
Equations \eqref{eq:shift} and \eqref{eq:split} give
$(\log\rho+\sum_S L_Q)/d\le1.38\cdot10^{-6}$ eventually.
Use \eqref{eq:J} and \eqref{eq:marks} in \eqref{eq:graph} and let
$\sigma$ tend to $1/2$. The resulting lower bound before the
concentration loss is at least
\begin{align*}
 &(1-\delta)\log 2+\frac{\log\pi+1.2249669172}{2}
      +0.025790931\\
 &\hspace{2cm}-(1/2-\delta)\,4.13867079-0.00000138
       >2.56\cdot10^{-7}.
\end{align*}
The \bt{MarginDirect}{rational certificate} only needs a margin
greater than $10^{-8}$. This leaves room for $4\eps$, the small slack in
the formal residue comparison and the error from the signature.
The \bt{DirectSequence}{sequence argument} gives
$\mathcal R\ge22\cdot10^{-10}$ eventually. Hence the ratio in
\eqref{eq:graph} diverges. As $e(U)\le |U|^2/2$, the sizes tend
to infinity as well. Taking logarithms proves the limsup bound.
\end{proof}

For comparison, setting $x=y=0$ for the distinguished pairs would
replace the marked contribution by
$(\log3+\log(728/729)-2\delta\log729)/18$. With the other parameters
fixed, this costs more than $2.39\cdot10^{-5}$ in the rate. The
resulting lower estimate is negative. Like Table~\ref{tab:group},
this comparison quantifies the effect of one change at the parameters
used in the proof.

\renewcommand{\running}{The real sum-product exponent}

\section{From the fixed field to a real set}\label{sec:real}

We return to the lower field $F$ in Theorem~\ref{th:family}.
In the plane each marked prime contributed two valuations
exchanged by conjugation. In $F$ there is just one valuation. We can still use both signs by measuring that valuation
relative to a fixed positive integer. Here $d=[F:\Q]$ and $n=r_1+r_2$
counts the infinite places of $F$.

\subsection{Previous work and the changes in the proof}
Bloom, Sawin, Schildkraut and Zhelezov \cite{BSSZ} disproved the
real sum--product conjecture by constructing sets of algebraic
integers in fields of growing degree. Their Section~5 gives the
numerical example $1.99999913$. Lemley and Chew \cite{LC} proved
near-quadratic growth for a class of lattice product constructions in
a fixed number field. Our fields have unbounded degree.
Althoefer \cite{Alt} obtained
$1.9993$ by refining the numerical argument. Zhang, Zeng and Wang
\cite{ZZW} gave $1.95835$ using unit fibers over smooth ideals and
a separate additive factor. Iqbal \cite{Iqbal,Iqbal2} used averaging
on the logarithmic unit torus and reported $1.94573$ after updating
the field estimate.

Our previous bound $1.90733$ \cite{Earlier} used exact signed orders
and a logarithmic shell. Here we retain that framework and improve
the exponent by $0.008361$. The main changes are as follows.
\begin{enumerate}
\item Theorem~\ref{th:family} allows a single norm,
$729$, in the finite-place
calculation. Subtracting a common integer from the prime orders
lets both signs occur even though we use algebraic integers. The
gain pays for the difference between a field root discriminant
bound $62.7194$ and the parameter $59.749$ in the comparison.
\item We condition on one more empirical mean in the shell. Its
summand includes $\theta(t-1)/(1+t)$, where $t$ is squared radius.
This term is positive in one tail and negative in the other.
It has a negative mean under the input law. It also improves the
pointwise comparison in a region where the same Gaussian mixture
without the term would fail. Section~\ref{sec:probe} quantifies
this tradeoff.
\item We keep the exponent in the counting inequality independent
of the parameter in the input density. Minimizing the entire
difference of logarithms before changing the exponent yields the
last $10^{-6}$ and leaves room to keep only one strict sign.
\end{enumerate}

\subsection{How the estimates fit together}\label{sec:plan}
We write $n$ for the number of infinite places of a field, and
use $d$ for its degree. All logarithms are natural. The input size
has a lower estimate with logarithm $nX$, up to small errors. The
additive estimate has logarithm at most $nY$ with similar errors.
For products the averaging argument controls the output
\emph{relative to the actual input count}. The two output estimates
lead to the same sufficient inequality
\begin{equation}\label{eq:gapgoal}
 \alpha X-Y\ge10^{-6},\qquad \alpha=1.898969 .
\end{equation}
The separate terms will be
\begin{equation}\label{eq:rates}
 X=\frac vn+h_0+H,\qquad
 Y=\frac wn+2h_0+H+\log2+\frac{r_1}{n}\log64 .
\end{equation}
Here $v,w$ include lattice volume and the restrictions at finite
primes, $H$ is the entropy of a one-dimensional density, $h_0$ is
a choice of height, and $r_1$ is the number of real embeddings.
Doubling logarithms in the product estimate accounts for the
$\log2$. The choice of $h_0$ makes the sum estimate match it before
the small cost of real embeddings.

\subsection{Choosing orders at the primes of norm 729}\label{sec:finite}

Apply Theorem~\ref{th:family} with $d$ sufficiently large. We use

\begin{equation}\label{eq:field}
 1\le r_1\le10^{-8}d,\qquad
 \rd(F)=|\disc F|^{1/d}\le \Zer=62.7194,\qquad
 |\calP|=d/18,\quad \Norm\mathfrak p=729\quad(\mathfrak p\in\calP)
\end{equation}
for a set $\calP$ of distinct prime ideals. In particular
$n=r_1+r_2$ satisfies $1.9999999n\le d\le2n$. The
\bsrc{UnitDistance/BinaryTower/SumSupply.lean}{field supply theorem}
derives \eqref{eq:field} directly from this arithmetic construction.

\subsubsection{An alphabet of signed orders}
Write $Q=729$, $\Delta=1-1/Q$, $k=|\calP|$ and $L=100$. For an
integer $a$ put $a_+=\max(a,0)$, $a_-=\max(-a,0)$ and
$\nu(a)=\boldsymbol{1}_{a<0}$. A word $x\in[-L,L]^\calP\cap\Z^\calP$
specifies elements $\xi\ne0$ in $\OO_F$ by the exact orders
\[
 \ord_{\mathfrak p}\xi=L+x_{\mathfrak p}
 \quad(\mathfrak p\in\calP).
\]
Here and below the orders at other primes are unrestricted apart
from integrality. In a product the orders are $2L+x_{\mathfrak p}
+y_{\mathfrak p}$. In a nonzero sum record only
$z_{\mathfrak p}=\min(0,\ord_{\mathfrak p}(\xi+\eta)-L)$. Then
\begin{equation}\label{eq:min}
 \min(0,x_{\mathfrak p},y_{\mathfrak p})\le z_{\mathfrak p}\le0 .
\end{equation}
In particular arbitrary cancellation is permitted. At a zero letter
of the sum word we impose just divisibility by $\mathfrak p^L$.
This is why the sum weights below pay the exact-order density
$\Delta$ only for negative letters.

Give each input letter the probability
\[
 p(a)=Z_I^{-1}r^{a_+}u^{a_-}A^{\nu(a)}
 \quad(-100\le a\le100),\qquad
 (r,u,A)=(0.49,0.412,1.061).
\]
For products and sums use auxiliary probability laws on $\Z$ and
$\Z_{\le0}$ respectively,
\begin{align*}
 p_P(a)&=Z_P^{-1}p_+^{a_+}p_-^{a_-},
   & (p_+,p_-)&=(0.6815,0.6275),\\
 p_S(a)&=Z_S^{-1}u^{a_-}(\Delta b)^{\nu(a)},
   & b&=1.7475 .
\end{align*}
Each $Z$ is the normalizing sum on the stated domain. For instance
$Z_S=1+\Delta b u/(1-u)$. Define four functions of one input letter,
\begin{align*}
 V(a)&=a\log Q,\qquad I(a)=\log\Delta-V(a)-\log p(a),\\
 P(a)&=\log(\Delta Z_P)-2\big(V(a)+a_+\log p_+ +a_-\log p_-\big),\\
 S(a)&=\log Z_S+2\big(a_-\log(Q/u)-\nu(a)\log b\big).
\end{align*}
The last two functions are chosen so that
\begin{align}
 \log\frac{\Delta Q^{-(a+a')}}{p_P(a+a')}
     &\le \tfrac12(P(a)+P(a')),\label{eq:pprice}\\
 \log\frac{\Delta^{\nu(z)}Q^{-z}}{p_S(z)}
     &\le \tfrac12(S(a)+S(a'))\qquad
           (\min(0,a,a')\le z\le0).\label{eq:sprice}
\end{align}
For \eqref{eq:pprice} use subadditivity of both parts of an integer
and $p_\pm<1$. For \eqref{eq:sprice} the function
$j\log(Q/u)-\boldsymbol{1}_{j>0}\log b$ is increasing and nonnegative
on nonnegative integers. Since $z_-\le\max(a_-,a'_-)$ its value
is at most the sum of the two input values.

\subsubsection{Extracting one family of words}\label{sec:words}
The \spref{At729}{one-prime computation} gives
\[
 \bbE I\ge0.37845975,\quad \bbE V\le1.5102366,\quad
 \bbE P\le-0.4781511,\quad \bbE S\le7.4847418 .
\]
These values can be reproduced from three moments. Write
$D(t)=\sum_{j=1}^{100}t^j=t(1-t^{100})/(1-t)$.
Then $Z_I=1+D(r)+A D(u)$, and the expectations of $a_+,a_-,\nu(a)$
are $rD'(r)/Z_I$, $A uD'(u)/Z_I$ and $A D(u)/Z_I$.
Each of the four functions is affine in these three variables.
For example the expectation of $I$ is
$\log(\Delta Z_I)-\bbE V-\bbE a_+\log r-\bbE a_-\log u-\bbE\nu\log A$.

Choose letters independently with law $p$. Since $k=d/18$, the
four expectations summed over $\calP$ and divided by $n$ are bounded
respectively below by $0.04205106$ and above by $0.1678041$,
$-0.05312786$, $0.8316380$. Each sum has variance $O(n)$. Restrict
to words for which all four sums differ from their means by at most
$10^{-8}n$. The resulting family $\T$ has probability at least
$1/2$ for sufficiently large $n$. Put
\[
 d_I(x)=\prod_{\mathfrak p}\Delta Q^{-x_{\mathfrak p}},
 \qquad
 d_S(z)=\prod_{\mathfrak p}\Delta^{\nu(z_{\mathfrak p})}Q^{-z_{\mathfrak p}} .
\]
Let $\mathcal Z$ consist of all sum words satisfying \eqref{eq:min}
for some two words in $\T$. We obtain
\begin{align}
 \sum_{x\in\T}d_I(x)&\ge e^{0.0420510n},&
 \sum_{\mathfrak p} V(x_{\mathfrak p})&\le0.1678042n\quad(x\in\T),
       \label{eq:words}\\
 \sum_{y\in\T+\T}d_I(y)&\le e^{-0.0531278n},&
 \sum_{z\in\mathcal Z}d_S(z)&\le e^{0.8316381n}.\notag
\end{align}
For the first sum multiply the lower bound for $\exp(\sum I)$ by
the probability of the input family, absorbing $1/2$ into the
rounding. For the others multiply the exponentials of
\eqref{eq:pprice} and \eqref{eq:sprice} by the corresponding output
probabilities and sum over distinct words. This avoids a multiplicity
loss when many inputs give the same output. See
\spref{MarkSource}{the selection of words},
\spref{MarkOutputs}{the two output bounds} and
\spref{MarkCancellation}{the ideal argument for sums}.

The center adjustment is dictated by the two output estimates.
If the input receives a log volume increase $\lambda n$, a product
receives $2\lambda n$ and a sum receives $\lambda n$. Equalizing
$2\lambda-0.0531278$ with $\lambda+0.8316381$ gives
\begin{equation}\label{eq:lambda}
 \lambda=0.8847659,\quad
 \lambda+0.0420510=0.9268169,\quad
 2\lambda-0.0531278=1.716404 .
\end{equation}

\subsection{Uniform counting in ideal lattices}\label{sec:gaussian}
For each infinite place $i$ let $m_i=1$ if it is real and $m_i=2$
otherwise. Use coordinates $\ell_i(\xi)=m_i\log|\xi|_i$ for
$\xi\ne0$, and write $T(x)=\sum_i x_i$. Thus
$T(\ell(\xi))=\log|\Norm_{F/\Q}\xi|$. Choose the constant vector
$b_0$ with
\[
 T(b_0)=L k\log Q+\lambda n .
\]
Let $\calI$ denote the union of the nonzero input classes from $\T$.
Let $\calS$ and $\calP_{\rm out}$ denote the corresponding nonzero
sum and product covers, with the order conventions of
Section~\ref{sec:finite}. They are invariant under multiplication by
units. Center the input and sum coordinates at $b_0$, and products
at $2b_0$.

For such a class $D$ with center $b_D$ put $y_D(\xi)=\ell(\xi)-b_D$.
For a nonnegative function $f$ on $\R^n$ set
\begin{equation}\label{eq:wave}
 W_D(f,z)=\sum_{\xi\in D}\exp(-T(y_D(\xi)))\,f(y_D(\xi)+z).
\end{equation}
The reference density is the tensor product $\Phi$ of
\[
 \phi_m(x)=a_m^{-1}\exp(x-e^{2x/m}),\qquad
 a_1=\sqrt\pi/2,\quad a_2=1 .
\]
Indeed each integrates to one by $r=e^{x/m}$. The factor
$e^{-T(y_D)}$ cancels the linear exponential in $\Phi$ and leaves
a Gaussian on the ideal lattice. Define
\begin{align}
 B_F&=r_2\log2+\tfrac12(d\log\pi-\log|\disc F|)
                          +r_1\log(2/\sqrt\pi),\notag\\
 v&=B_F+\lambda n+\log\sum_{x\in\T}d_I(x),
 &w&=B_F+1.716404n .\label{eq:vw}
\end{align}
In particular $v\ge B_F+0.9268169n$. We use
\[
 D_*=59.749,\quad \Lambda=2\log D_*-\tfrac45,\quad
 L_*=\log(2\pi/D_*).
\]
Here $D_*$ is a comparison parameter. From \eqref{eq:field},
\begin{equation}\label{eq:volume}
 \frac{B_F}{n}\ge\log(2\pi/\Zer)\ge L_*-0.048519.
\end{equation}
Indeed the exact first bound includes the additional term
$(r_1/n)(\frac12\log\Zer-\log\pi)\ge0$, and
$\log(\Zer/D_*)<0.048519$.

\begin{lemma}[Gaussian count]\label{le:flat}
For sufficiently large $n$ and every $z$ with $T(z)\le-\Lambda n$,
\[
 \tfrac12e^v\le W_{\calI}(\Phi,z)\le2e^v,\quad
 W_{\calS}(\Phi,z)\le2e^w,\quad
 W_{\calP_{\rm out}}(\Phi,z)\le2e^w .
\]
\end{lemma}
\begin{proof}
We use the \spref{IdealTheta}{ideal theta formula} and its
\spref{IdealError}{uniform error estimate}. For nonzero elements
of an integral ideal $J$ and center $b_D$, the main term is
$\exp(B_F+T(b_D))/\Norm J$. Its relative error is at most $e^{-n}$
provided
\begin{equation}\label{eq:theta}
 T(z)-T(b_D)+\log\Norm J\le -(2\log\Zer-1)n .
\end{equation}
For the estimate, Poisson summation gives the dual ideal of norm
$(|\disc F|\Norm J)^{-1}$. Applying the arithmetic--geometric
mean inequality to the weighted embedding coordinates of a nonzero
dual element gives dual quadratic form at least $3d$ under
\eqref{eq:theta}. The \spref{IdealError}{Gaussian tail bound}
then gives the indicated error, including deletion of the origin.
The dependence on $z$ is only through its total.

To impose exact orders, apply inclusion--exclusion over primes where
equality is required. The extra log norm of an excluded product is
at most $k\log Q\le0.7324083 n$. For inputs, the left side of
\eqref{eq:theta} is therefore at most
\[
 (-\Lambda-\lambda+0.1678042+0.7324083)n
 \le-(2\log\Zer-1)n.
\]
Here $\Lambda-(2\log\Zer-1)>0.10$. For products double the
$\lambda$ and $0.1678042$ terms, and for sums replace $0.1678042$
by zero. Both estimates still suffice. With $j$ exact-order
conditions the main term acquires the factor $\Delta^j$, and
the relative error is bounded by
$e^{-n}((1+1/Q)/\Delta)^j$, which tends to zero uniformly for
$j\le k$. In particular the main term is accurate within a factor
two. Summing the disjoint input classes and bounding the outputs by
their covers now gives the lemma by \eqref{eq:words}--\eqref{eq:vw}.
See \spref{Volumes}{the lattice estimates for unions} and
\spref{MarkBudget}{the three checks of \eqref{eq:theta}}.
\end{proof}

\subsection{One translate for inputs and products}\label{sec:translate}
\subsubsection{The input law and the shell}
Fix the parameters
\[
 c=0.10103,\quad s=26/23,\quad q=2s-1,\quad \kappa=2sc,\quad J=8.01140.
\]
Define a density on the logarithmic coordinate by
\begin{equation}\label{eq:law}
 U(x)=2s\log(1+e^x),\quad G(x)=U(x)-x,\quad
 f(x)=Z^{-1} e^{-cG(x)},\quad Z=\int_\R e^{-cG(x)}\,dx.
\end{equation}
It has exponentially decreasing tails. With $X_0$ of law $f$ put
\[
 \mu=\bbE X_0,\quad E=\bbE G(X_0),\quad H=\log Z+cE,\qquad
 h_0=E-H+\log J-\log 2,\qquad R=h_0-\mu .
\]
The value of $J$ is justified in Section~\ref{sec:sum}.
The height choice amounts to $R+\mu+E+\log J=2h_0+H+\log2$.
This balances the additive and multiplicative rates.

We will use $h_0\ge\Lambda+0.01$ and $\mu\le-2$.
For the first, $G(tx)\le tG(x)$ for $t\ge1$ follows from
$1+e^{tx}\le(1+e^x)^t$. Integrate
$e^{-cG(tx)}\ge e^{-cG(x)}(1-c(t-1)G(x))$ and use $t=1000/999$
to get $cE\ge0.999$. Together with $Z\le(1+1/q)/c$ this suffices.
For the second, on $x\ge0$ the unnormalized densities at $x,-x$
are respectively $e^{-qcx}$ and $e^{-cx}$ times
$(1+e^{-x})^{-\kappa}\in[1-\kappa e^{-x},1]$. Integration against
$x$ gives $Z\mu\le(qc)^{-2}-c^{-2}+\kappa$, which implies the claim.
See \spref{Height}{the dilation argument} and
\wide{Mean}{the signed first moment}. In particular, with
$h=10^{-8}n$ we have
\begin{equation}\label{eq:room}
 Rn\ge\Lambda n+n\log 6+4h .
\end{equation}

Let $\psi$ be the bounded function specified in
Section~\ref{sec:sum}, and let $\bar\psi=\bbE\psi(e^{X_0})$.
Define the input shell $\mathcal A$ by the three inequalities
\begin{equation}\label{eq:shell}
 |T(x)-n\mu|\le h,\quad
 \left|\sum_iG(x_i)-nE\right|\le h,\quad
 \left|\sum_i\psi(e^{x_i})-n\bar\psi\right|\le h .
\end{equation}
Its probability under $f^{\otimes n}$ tends to one by the variance
bound. If $x,x'\in\mathcal A$, convexity of $G$ implies that
$y=x+x'$ belongs to the larger shell $\mathcal B$ defined by
\[
 |T(y)-2n\mu|\le2h,\qquad \sum_iG(y_i/2)\le nE+h .
\]
We need no convexity condition on $\psi$. Put
\[
 F_A=\boldsymbol{1}_{\mathcal A} f^{\otimes n},\qquad
 F_P(y)=\boldsymbol{1}_{\mathcal B}(y)2^{-n}\prod_i f(y_i/2).
\]

\subsubsection{An averaging inequality}
Each $W_D$ is periodic in the lattice of unit logarithms in the
hyperplane $T=0$. This follows by changing $\xi$ by a unit in
\eqref{eq:wave}. Choose a fundamental domain for the lattice and
give it Haar probability measure. Integrate also in the real
coordinate $T(z)$ using Lebesgue measure.

\begin{lemma}\label{le:one}
There exists $z$ with $|T(z)+Rn|\le4h$ such that
\begin{equation}\label{eq:select}
 e^v+e^{v-w}W_{\calP_{\rm out}}(F_P,2z)
                  <10000\,W_{\calI}(F_A,z).
\end{equation}
\end{lemma}
\begin{proof}
Here are the averaging details. For $g$ on $\R^n$ write
$\mathcal L_a g(t)=\int_{|T(x)-t|\le a}g(x)\,dx$.
Unfolding each orbit of units in the torus integral of $W_D(g,z)$
over $|T(z)-t|\le a$ gives a positive weighted sum of
$\mathcal L_a g(t+T(y_D(\xi)))$ over orbit representatives.
For each orbit the weight is independent of $g,t,a$, because
the prefactor in \eqref{eq:wave} is constant there. Torsion units
only multiply this weight. This is the
\spref{SectorAverage}{orbit formula}. Doubling on the torus
preserves Haar probability, so averaging $W_D(g,2z)$ uses the doubled
total interval with a factor $1/2$.

Let $m$ be the mean of $T$ under the reference density $\Phi$.
It is nonpositive, by Jensen's inequality applied to $e^{2x/m_i}$
under each $\phi_{m_i}$. Put $g(t)=\mathcal L_h\Phi(t)$.
The function $g$ is log-concave by convolution of log-concave
functions, and $g(m)\ge0.99$ for large $n$ since the variance of
$T$ is $O(n)$. For every real $u$,
\begin{align}
 64g(m-h_0 n+u)
 &\le100\mathcal L_{4h} F_A(-Rn+u)\notag\\
 &\quad+g(m-h_0 n+u-3h)+g(m-h_0 n+u+3h).
 \label{eq:slabA}
\end{align}
Indeed if $|u-h_0 n|\le3h$ the indicated slab contains all of
$\mathcal A$, which has probability at least $0.98$.
Otherwise, $g(m\pm3h)\le0.01$ by disjointness from the central
interval. Log-concavity makes the ratio for each further step of
$3h$ away from the center at most $0.01/0.99$. This gives
\eqref{eq:slabA} on either tail. For products,
\begin{equation}\label{eq:slabP}
 \mathcal L_{8h} F_P(-2Rn+u)
           \le2\mathcal L_{11h}\Phi(m-2h_0n+u).
\end{equation}
The left side vanishes unless $|u-2h_0n|\le10h$. In that range
the right slab contains the central interval of width $2h$.

Unfold \eqref{eq:slabA} and apply Lemma~\ref{le:flat} to the
three reference integrals. The bound on $h_0$ places each of them
in the permitted range. On $|T(z)+Rn|\le4h$ the integral of
$W_{\calI}(F_A,z)$ is at least $(64-4-4)he^v/100$.
By \eqref{eq:slabP}, the integral there of
$W_{\calP_{\rm out}}(F_P,2z)$ is at most $88he^w$, even discarding
the factor $1/2$. The integral of the left side of \eqref{eq:select}
is thus at most $96he^v$, whereas the right side integrates to at
least $5600he^v$. This proves existence of a common $z$.
The formal proof uses the \spref{Control}{slab comparisons} and
\wide{Selection}{selection with the extra statistic}.
\end{proof}

For this $z$ take $S_0=\{\xi\in\calI:y_{\calI}(\xi)+z\in\mathcal A\}$.
This is finite since $G$ grows linearly in both tails, so the shell
bounds each embedding of a lattice point. Put
$N_0=|S_0|$, $P_0=|S_0 S_0|$. Every product lies in the product
cover at translate $2z$ and satisfies the conditions of $\mathcal B$.
For an input, $T(y_{\calI}(\xi))$ differs from $nh_0$ by at most $5h$,
and for a product the corresponding error is at most $10h$.
Substituting the densities in \eqref{eq:select} gives
\begin{equation}\label{eq:weightedcount}
 e^v+e^{v-w}P_0\,e^{-n(2h_0+H+\log2)-12h}
     <10000N_0\,e^{-n(h_0+H)+6h}.
\end{equation}
In particular a translate with unusually many inputs is allowed to
have proportionally more products. The argument does not require
simultaneous separate bounds on the two counts at a typical translate.

\subsection{Controlling the sums by a radial comparison}\label{sec:sum}
\subsubsection{The additional statistic}
For $t\ge0$ put
\begin{equation}\label{eq:bshift}
 \psi_0(t)=\sum_{j=2}^{15}c_j\frac{t}{(1+t)^j},\qquad
 \psi(t)=\psi_0(t)+\theta\,\frac{t-1}{1+t},\qquad
 \theta=0.037322.
\end{equation}
The coefficients are given as exact decimals in Table~\ref{tab:stat}.
The original terms vanish both at zero and at infinity. The added
term is antisymmetric under $t\mapsto1/t$. It changes the two limiting
values in opposite directions.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rr@{\hspace{3em}}rr@{}}
\toprule
$j$ & $c_j$ & $j$ & $c_j$\\\midrule
2 & $0.374602$ & 9 & $2414451.318111$\\
3 & $-129.074492$ & 10 & $-5068030.182080$\\
4 & $1641.102183$ & 11 & $7079499.312685$\\
5 & $-8733.066810$ & 12 & $-6611969.906871$\\
6 & $13689.198879$ & 13 & $3979182.355779$\\
7 & $96514.359780$ & 14 & $-1398117.862388$\\
8 & $-716201.828646$ & 15 & $218207.342770$\\
\bottomrule
\end{tabular}
\caption{The \wide{Charge}{rational statistic} used in the third
condition of \eqref{eq:shell}.}\label{tab:stat}
\end{table}

The substitution $t=e^x$ in \eqref{eq:law} gives the beta-prime
density proportional to $t^{c-1}(1+t)^{-\kappa}$. Consequently, if
$M_j=\bbE(1+e^{X_0})^{-j}$, then
\[
 M_0=1,\qquad M_{j+1}=\frac{\kappa-c+j}{\kappa+j}M_j,\qquad
 \bar\psi=\sum_{j=2}^{15}c_j(M_{j-1}-M_j)+\theta(1/s-1).
\]
In particular the shift contributes a negative amount exactly
linear in $\theta$. The \wide{Moment}{rational moment calculation}
gives $\bar\psi\approx-0.02322195926$ and
\begin{equation}\label{eq:toll}
 2s(\bar\psi+10^{-8})\le \tau=-0.0525017 .
\end{equation}
Write $C(x)=U(x)+2s\psi(e^x)$. On the input shell,
\begin{equation}\label{eq:charge}
 \sum_i C(x_i)\le n(\mu+E+\tau)+2h,
\end{equation}
since $U(x)=G(x)+x$. Thus a pointwise majorant depending on $C$
can use a smaller average cost than one based on $U$ alone.

\subsubsection{A mixture and its integral}
Let $a=0.50415$, $B=0.490813$ and take the pairs
\[
 (\lambda_j,b_j)_{j=1}^4=\big((0.07401,0.010151),
 (0.20822,0.117514),(1.20195,0.284501),(6,0.242132)\big).
\]
Define the decreasing function
\begin{align}
 \mathcal M(z)&=B\int_0^1 y^{s-1}e^{-ayz}\,dy+
                      \sum_{j=1}^4 b_j e^{-\lambda_j z},\quad z\ge0 ,
                         \label{eq:mix}\\
 J_{\rm raw}&=\int_0^\infty\mathcal M(z)\,dz
       =\frac{B}{a(s-1)}+\sum_j\frac{b_j}{\lambda_j}
       \le8.44244,\qquad e^\tau J_{\rm raw}\le J .\notag
\end{align}
The last comparison follows by truncating the nonnegative series
of $e^{-\tau}$ at degree five. See
\wide{Config}{the parameters} and \wide{Fee}{the integrated cost}.

\begin{lemma}[Radial comparison]\label{le:radial}
For $u,v\ge0$ put
$D(u,v)=(1+u^2)(1+v^2)\exp(\psi(u^2)+\psi(v^2))$.
Then
\begin{equation}\label{eq:radial}
 D(u,v)^{-s}\le\mathcal M((u+v)^2).
\end{equation}
Also $D(u,v)\ge1/4$ and $(u+v)^2\le4D(u,v)$.
\end{lemma}
\begin{proof}
The \wide{Far}{polynomial estimates} give $\psi(t)\ge-0.37$
for $t\ge0$. The last two claims follow from $e^{-0.74}>1/4$
and $(1+u^2)(1+v^2)=(u+v)^2+(1-uv)^2$.

\smallskip\noindent\emph{The compact part.}
For $u+v\le12$ the proof uses affine lower bounds $l_I$ on
$F(u)=\log(1+u^2)+\psi(u^2)$ on each of $186$ intervals $I$ covering
$[0,12]$. Each interval has rational endpoints and endpoint heights
in units of $10^{-9}$. If $m$ is its midpoint, use
\[
 \log(1+u^2)\ge \log(1+m^2)+1-\frac{1+m^2}{1+u^2}
\]
with a certified lower value for the logarithm on the right.
Subtract $l_I$ and multiply by $(1+u^2)^{15}$. The polynomial of
degree at most $31$ has nonnegative Bernstein coefficients on $I$.
Equivalently, for endpoints $l,r$, substitute $(l+rx)/(1+x)$
and multiply by $(1+x)^{31}$ to obtain a polynomial with nonnegative
coefficients. See the \wide{Segment}{input test}.

The output bounds have the form
$\exp(-d_0-k_0 z)\le\mathcal M(z)$ on $[0,144]$, $k_0\ge0$.
To check each, multiply by $\exp(d_0+k_0 z)$ and minorize each tilted
exponential at a center $r_0$ by
\[
 A_\lambda(1+(k_0-\lambda)(z-r_0)),
 \qquad 0\le A_\lambda\le e^{d_0+(k_0-\lambda)r_0}.
\]
This is valid even where the linear factor is negative, by first
bounding the exponential of the increment below by its tangent.
For $\lambda=ay$ in the continuous part, expand
$\exp(ar_0(1-y))$ with nonnegative terms. Integrating the truncated
expansion and its product with $y$ uses only beta integrals with
integer second parameter. The resulting bound is affine, so it
suffices to test that it is at least one at $0$ and $144$.
This is the \wide{Support}{supporting line argument} and
\wide{Line}{the rational endpoint test}.

For each unordered pair of intervals $I,I'$ choose one of $104$
certified lines. Verify
\[
 s(l_I(u)+l_{I'}(v))\ge d_0+k_0(u+v)^2
\]
at all four corners. The difference is concave, so the four tests
cover the entire rectangle. The line bound for $\mathcal M$ is then
used only where $(u+v)^2\le144$. The
\wide{Table}{integer table} checks
$186\cdot187/2=17391$ pairs. For an independent reproduction of the
corner test, if $x,y$ and $x',y'$ are integer abscissas and heights
at the two endpoints in units of $10^{-9}$, and $d,k$ are the
intercept and slope in units of $10^{-12}$, the test reads
\[
 23\big(d\,10^{18}+k(x+x')^2\big)\le26\cdot10^{21}(y+y').
\]
See \wide{Cells}{the interpolation proof} and
\wide{Compact}{the compact comparison}.

\smallskip\noindent\emph{The unbounded part.}
Put $A(u)=(1+u^2)\psi_0(u^2)$. From $e^x\ge1+x$ we have
\begin{align}
 D(u,v)-(u+v)^2\ge{}&(1-uv)^2+(1+v^2)A(u)+(1+u^2)A(v)
                     \notag\\
                    &+0.074644\big((uv)^2-1\big).\label{eq:btail}
\end{align}
The last summand is the exact combined contribution of the two
shifts after clearing denominators. Suppose $u\ge v$, $u+v\ge12$.
The \wide{Far}{one-variable polynomial bounds} are
\[
 \begin{array}{c|ccccc}
 t&[0,1/5]&[0,1/3]&[0,\infty)&t^2\ge36&t^2\ge136\\\hline
 A(t)\ \text{at least}&1.5t^2&0&-0.37t^2&-2.05&-0.5 .
 \end{array}
\]
For $v\le1/5$ use the first and last estimates. The resulting
quadratic in $uv$ is positive, since
$2.574644(uv)^2-2uv+0.425356>0$. For $1/5\le v\le1/3$ we have
$uv\ge2$ and $(1-uv)^2\ge1$, sufficient with $A(u)\ge-0.5$.
For $v\ge1/3$ use $u\ge6$, $uv\ge35/9$ and
$(1-uv)^2\ge0.55(uv)^2$ with the middle and fourth estimates.
These give $D(u,v)\ge(u+v)^2$ in all cases.

For $z\ge144$ the integral in \eqref{eq:mix} extended to infinity
is $B\Gamma(s)(az)^{-s}\ge z^{-s}$
by the \wide{Gamma}{gamma bound}. The omitted integral is at most
$B e^{-az}/(az-(s-1))$ by $\log y\le y-1$ for $y\ge1$.
It is covered by $b_1e^{-\lambda_1 z}$ since
$B\le b_1(144a-(s-1))$ and $\lambda_1<a$. This proves
\eqref{eq:radial}. See \wide{Tail}{the final tail comparison}.
\end{proof}

\subsubsection{Two tests for the size of the shift}\label{sec:probe}
The following supplementary calculation isolates the contribution of
the shift. It is independent of the Lean proof of the exponent.

\begin{proposition}\label{prop:interval}
Keep $\psi_0$, $s$ and the mixture \eqref{eq:mix} fixed. If
\eqref{eq:radial} holds for every pair with the parameter $\theta$
in \eqref{eq:bshift}, then
\[
              0.036671<\theta<0.037500 .
\]
Let $J_{\rm eff}(\theta)=J_{\rm raw}\exp(2s\bar\psi_\theta)$,
where the input law is fixed and the subscript indicates the shift.
Then
\[
 J_{\rm eff}(\theta)>8.01025,\qquad
 1-\frac{J_{\rm eff}(\theta)}{J_{\rm eff}(0.037322)}<0.00004644 .
\]
Requiring also $J_{\rm eff}(\theta)\le8.01140$ forces
$\theta>0.036952$.
\end{proposition}
\begin{proof}
Writing $D_\theta$ for the corresponding expression, the comparison
requires $F_\theta=\mathcal M((u+v)^2)^{23}D_\theta(u,v)^{26}\ge1$.
The coefficient of $\theta$ in $\log F_\theta$ is
\[
 52\frac{(uv)^2-1}{(1+u^2)(1+v^2)}.
\]
It is negative at the origin and positive at the second pair in the
following table. The third row gives a simpler failure of the
unshifted comparison at equal radii.
\[
 \begin{array}{rrrc}
 u&v&\theta&\text{strict upper bound on }F_\theta\\\hline
 0&0&0.037500&0.99997\\
 1.722&1.063&0.036671&0.9999995\\
 1.4&1.4&0&0.56
 \end{array}
\]
Here is a rational recipe for all three strict inequalities.
Let $T(x)=\sum_{j=0}^{180}x^j/j!$. Put $z=(u+v)^2$ and
$w=26(\psi(u^2)+\psi(v^2))$ with the indicated $\theta$.
In each row $w<0$. Since $e^x\le T(x)$ for $x\le0$, it suffices to
compare the following rational number with the displayed bound,
\[
 \left(B\sum_{j=0}^{180}\frac{(-az)^j}{j!(s+j)}+
             \sum_i b_iT(-\lambda_i z)\right)^{23}
 \big((1+u^2)(1+v^2)\big)^{26}T(w).
\]
Direct substitution gives upper values below $0.999965$,
$0.99999944$ and $0.558$, respectively. Monotonicity in the
first two rows proves the bounds on $\theta$ from the pointwise test.

For the integral, the moment formula gives
\[
 \log\frac{J_{\rm eff}(\theta)}{J_{\rm eff}(0.037322)}
 =-2(s-1)(\theta-0.037322)>-\frac{267}{5750000}.
\]
Use $e^{-x}\ge1-x$ to obtain the relative bound.
For the absolute bounds, let $w=2s\bar\psi_\theta$.
Substituting the rational moments into
$J_{\rm raw}\sum_{j=0}^5 w^j/j!\le J_{\rm eff}(\theta)$
gives lower bounds $8.0102549$ at $0.037500$ and
$8.01140015$ at $0.036952$. The function is decreasing in
$\theta$, as claimed.
\end{proof}
At the chosen coefficient, the degree-five and degree-six Taylor sums
give $8.01062<J_{\rm eff}(0.037322)<8.01063$. This calculation
omits the common factor $\exp(2s\cdot10^{-8})$ for the shell tolerance,
which cancels in the ratio. The constant $8.01140$ in the proof also
allows for rounding. The interval in Proposition~\ref{prop:interval}
is necessary. Sufficiency at other shifts and optimization over
other mixtures remain separate questions.

\subsubsection{From the comparison to a sumset bound}
Use the measure $\nu$ on $(0,6]$ defined by the image of
$B y^{s-1}\,dy$ on $(0,1)$ under $y\mapsto ay$, together with the
four point masses $b_j$ at $\lambda_j$. Put
\[
 M_m(z)=\int \exp\big(-(\lambda e^z)^{2/m}\big)\,d\nu(\lambda).
\]
Then $M_2(z)=\mathcal M(e^z)$ and $\int\lambda^{-1}d\nu=J_{\rm raw}$.
For a nonzero sum write $x,x'$ for its two input coordinates in
\eqref{eq:shell}, and $z'$ for the corresponding translated
coordinate of the sum. Set $u=e^{x/2}$, $v=e^{x'/2}$.
The triangle inequality gives $e^{z'}\le(u+v)^2$ at both kinds
of place. At a complex place Lemma~\ref{le:radial} gives
\[
 M_2(z')\ge \exp\big(-(C(x)+C(x'))/2\big)=D(u,v)^{-s}.
\]
At a real place $e^{z'}\le4D(u,v)$ and $4D(u,v)\ge1$.
Restrict the continuous integral to $0<y\le1/(4D(u,v))$
and use $e^{-x}\ge1-x$ to get
\[
 M_1(z')\ge B(4D(u,v))^{-s}\left(\frac1s-\frac{a^2}{s+2}\right)
                 \ge D(u,v)^{-s}/64 .
\]
See the \wide{RealPlace}{real-place comparison}. Multiplying over
places and using \eqref{eq:charge} gives a lower bound
$\exp(-n(\mu+E+\tau)-2h-r_1\log64)$ for every nonzero sum.

Conversely, for each choice of rates $\lambda_i$ the translated
Gaussian uses the vector $z+(\log\lambda_i)_i$, with total at most
$-\Lambda n$ by \eqref{eq:room}. Lemma~\ref{le:flat} and the
definition of $\Phi$ bound the sum of these Gaussians over the sum
cover by $2e^{w-T(z)}\prod_i\lambda_i^{-1}$, since $a_{m_i}\le1$.
Integrate over $\nu^{\otimes n}$ to get
$2e^{w-T(z)}J_{\rm raw}^n$. Comparing with the preceding lower
bound and adding the possible zero sum yields
\begin{equation}\label{eq:sumset}
 |S_0+S_0|\le1+2\exp\big(w+n(2h_0+H+\log2)+r_1\log64+6h\big).
\end{equation}
Here we used $-T(z)\le nR+4h$, $e^\tau J_{\rm raw}\le J$ and the
identity defining the height. This is the
\wide{Product}{product of local comparisons} followed by
\wide{Transfer}{the sumset count}.

\subsection{The last decimal place and the sign restriction}\label{sec:finish}
\subsubsection{Minimizing the complete rate difference}
First put $\alpha_0=2-c=1.89897$. In \eqref{eq:rates} replace
$v/n,w/n$ temporarily by $L_*$ and omit the real-place penalty.
The difference $\alpha_0 X-Y$ then simplifies to
\begin{equation}\label{eq:gap}
 g=\log Z+(1-c)(L_*-\log 2)-c\log J .
\end{equation}
Indeed the energy terms cancel using $H=\log Z+cE$.
A lower bound for $Z$ with no special-function evaluation is obtained
by splitting the integral at zero. For $x\ge0$ expand
\[
 (1+e^{-x})^{-\kappa}
 =2^{-\kappa}\sum_{j\ge0}\frac{(\kappa)_j}{2^j j!}(1-e^{-x})^j ,
\]
where $(\kappa)_j$ is the rising factorial. All terms are nonnegative.
With $B_0(t)=1/t$ and $B_{j+1}(t)=(j+1)B_j(t)/(t+j+1)$, integration
gives
\[
 2^\kappa Z\ge
 \sum_{j=0}^{20}\frac{(\kappa)_j}{2^j j!}
              \big(B_j(c)+B_j(qc)\big)>20.41843897 .
\]
Using $\log(20.41843897)\ge3.01643836$,
$\log J\le2.08086553$, $\log(D_*/\pi)\le2.94542281$ and
$\log2\le0.693147181$ gives $g\ge0.00003610$
(\spref{ReserveGap}{finite series comparison}).

In the actual difference the coefficient of $B_F/n$ is
$\alpha_0-1>0$. By \eqref{eq:volume} and
$r_1\log64/n\le0.0000005$, at the lower endpoint for the volume
and the lower input estimate the difference is at least
\begin{align*}
 &0.00003610+1.89897\cdot0.9268169-1.716404\\
 &\hspace{2cm}-0.89897\cdot0.048519-0.0000005
       =0.000011963163 .
\end{align*}
Decreasing $\alpha_0$ by $10^{-6}$ costs $10^{-6}X$.
A lower bound on $X$ by itself has the wrong direction for this step.
Instead minimize $\alpha X-Y$ directly. The coefficient of $B_F/n$
is still $0.898969>0$ and extra input mass can only help. At this
same endpoint we need an \emph{upper} bound on
\[
 X_* =L_*-0.048519+0.9268169+E+\log J-\log2 .
\]

On the two half-lines, $G(\pm x)$ for $x\ge0$ is $b x$ plus
$2s\log(1+e^{-x})$, for $b=q,1$ respectively. Bounding the latter
term by $2s e^{-x}$ and the density numerator by $e^{-bcx}$ gives
\[
 ZE\le \sum_{b\in\{1,q\}}
         \left(\frac{b}{(bc)^2}+\frac{2s}{1+bc}\right)<179.732.
\]
The series through degree eight already gives $Z\ge17.42$.
Thus $E\le10.32$. Using $L_*-\log2\le-2.65$ and $\log J\le2.081$
gives $X_*\le10.65$. We conclude
\begin{equation}\label{eq:reserve}
 \alpha X-Y\ge0.000011963163-0.00001065
                =0.000001313163>10^{-6}.
\end{equation}
The \spref{EnergyBound}{energy bound} and
\spref{ReserveGap}{endpoint argument} establish this comparison
without imposing an upper bound on the actual input size.

\subsubsection{One strict sign}
\begin{proof}[Proof of Theorem~\ref{th:sum}]
Choose $n$ sufficiently large, in particular $n\ge10^{14}$.
We have $X\ge5$ by \eqref{eq:volume}, the input estimate and
$cE\ge0.999$. Put $A_0=N_0/4$ and
\[
 N_-=\exp(n(X-10^{-7})),\qquad P_+=\exp(n(Y+2\cdot10^{-7})).
\]
By \eqref{eq:reserve}, $P_+\le N_-^\alpha$.
Since $\log40000\le10^{-9}n$ and $h=10^{-8}n$, division of
\eqref{eq:weightedcount} by $e^v$ gives
\[
 1+P_0 e^{-nY-12h}
      \le 40000 A_0 e^{-nX+6h}.
\]
Keeping just the first term yields $A_0\ge N_-\ge n$.
Keeping just the second yields
$P_0\le A_0P_+/N_-$, since $18h+\log40000\le3\cdot10^{-7}n$.
Thus $P_0\le A_0N_-^{\alpha-1}\le A_0^\alpha$.
By \eqref{eq:sumset},
$|S_0+S_0|\le1+2e^{nY+6h}\le N_-^\alpha$ for sufficiently
large $n$, using the same gap. See \spref{ReserveRates}{the finite
inequalities}.

Take a real embedding of $F$. It is injective and respects both
operations. At least a quarter of any set of two or more distinct
reals has one strict sign, even allowing for zero. Retain such a
subset and negate it if it is negative. Negation reflects
the sumset and preserves the product set. Thus the
resulting positive set $A$ has $|A|\ge A_0\ge n$ and
$M(A)\le A_0^\alpha\le |A|^\alpha$. Raising to the millionth power
gives \eqref{eq:exact}. As $n$ can be arbitrarily large, taking
logarithms at the attained sizes proves the liminf assertion.
The \spref{SignChoice}{sign selection} and
\spref{ReserveTransfer}{transfer to the reals} complete the proof.
\end{proof}

\subsection{One positive set for sums, differences and products}\label{sec:difference}

The factor of four reserved in the proof carries more information
than is needed for Theorem~\ref{th:sum}. Write
$A-A=\{x-y:x,y\in A\}$.

\begin{corollary}\label{cor:difference}
There are arbitrarily large finite sets $A$ of positive real
algebraic integers such that, for $\alpha=1.898969$,
\[
 2|A+A|+|A-A|+|AA|
 \le 3\cdot2^{-\alpha}|A|^\alpha<|A|^\alpha .
\]
\end{corollary}
\begin{proof}
Use the nonzero input set $S_0$ from the proof before the choice
of sign. Let $U=S_0\cup(-S_0)$, and let $\sigma$ be the real embedding.
The conditions on the input to \eqref{eq:sumset} are pointwise.
Negation changes neither a prime order nor a log absolute value.
Thus $U$ satisfies the same conditions, with the same translate and
the same sum cover. The right side of \eqref{eq:sumset} is independent
of the number of inputs. Apply that estimate to $U$ and keep the
product estimate for $S_0$ itself. We get
\[
 |U+U|\le (|S_0|/4)^\alpha,\qquad |S_0S_0|\le (|S_0|/4)^\alpha.
\]
Now take $A=\{|\sigma(x)|:x\in S_0\}$. Its elements are algebraic
integers and $|A|\ge |S_0|/2$. The two disjoint sets $A+A$ and
$-(A+A)$ lie in $\sigma(U+U)$, as does $A-A$. Moreover $AA$ is the
image of $S_0S_0$ under $x\mapsto|\sigma(x)|$. Summing these three
bounds proves the first inequality. The second uses $\alpha>5/3$
and $2^5>3^3$.
\end{proof}
The relevant hypotheses can be read directly in
\bsrc{UnitDistance/SumWide/Selection.lean\#L267}{\texttt{pick\_thin}},
\bsrc{UnitDistance/SumWide/Transfer.lean\#L64}{\texttt{sum\_thin}} and
\bsrc{UnitDistance/SumProduct/ReserveRates.lean\#L25}{\texttt{reserve\_rates}}.
The corollary uses the sign invariance inside the proof. It does
not follow just by applying the statement of Theorem~\ref{th:sum}.

\renewcommand{\running}{Guide to the Lean proofs}

\section{Lean declarations and reproducibility}\label{sec:lean}

The links below identify the formal results used in this paper.
Each repository has its own statement and proof. The conclusions
of Theorems~\ref{th:planar} and \ref{th:sum} can be checked independently. The additional
sign argument in Corollary~\ref{cor:difference} is proved here in the text.

\subsection{Planar unit distances}

The public theorem
\asrc{Solution.lean}{\texttt{PlanarUnitDistance84.sequence}} uses the
filtered Cartesian square and divides its cardinality by two.
The \bt{Strong}{real-coordinate and limsup statements} give the two
usual formulations. For a short path through the argument, start
with \asrc{UnitDistance/BinaryTower/Strong.lean\#L22-L25}{\texttt{ProfileDirect.realized}}.
It applies the arithmetic construction at each depth, then the
analytic reduction. The links below go to the relevant declarations
in the cited revision. We omit namespace prefixes.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\toprule
Step & Lean declaration\\
\midrule
Two local constructions &
\asrc{UnitDistance/BinaryTower/CyclingEnd.lean\#L20}{\texttt{first\_place}},
\asrc{UnitDistance/BinaryTower/CyclingEnd.lean\#L30}{\texttt{second\_place}}\\
Identities in Section~\ref{sec:localcount} &
\asrc{UnitDistance/BinaryTower/DirectBook.lean\#L50}{\texttt{DirectCode.checked}}\\
Five versus six common entries &
\asrc{UnitDistance/BinaryTower/DirectPrice.lean\#L38-L42}{\texttt{DirectGrowth.five}, \texttt{DirectGrowth.six}}\\
Dimension at most $21$ &
\asrc{UnitDistance/BinaryTower/CoinFiveRank.lean\#L84}{\texttt{Rows.second}}\\
Uniform tail estimate &
\asrc{UnitDistance/BinaryTower/CoinFiveTail.lean\#L128}{\texttt{uniform}}\\
Arithmetic fields from the two places &
\asrc{UnitDistance/BinaryTower/CoinFiveAssembly.lean\#L71}{\texttt{arithmetic\_of\_local}}\\
Critical-line input for each field &
\asrc{UnitDistance/BinaryTower/CriticalLine.lean\#L27-L31}{\texttt{BinaryTower.online}}\\
Profiles and final numerical margin &
\asrc{UnitDistance/BinaryTower/MarginDirect.lean\#L167}{\texttt{from\_integrals}}\\
From the tower to the sequence &
\asrc{UnitDistance/BinaryTower/DirectTower.lean\#L28}{\texttt{sequence\_from\_tower}}\\
Real coordinates &
\asrc{UnitDistance/BinaryTower/Strong.lean\#L36-L41}{\texttt{unit\_distance\_coordinates\_1048048}}\\
Exponent in item 84a &
\asrc{UnitDistance/BinaryTower/Strong.lean\#L44-L47}{\texttt{unit\_distance\_limsup\_1048048}}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Real sum-product bounds}

The theorem \bsrc{Solution.lean}{\texttt{RealSumProduct84.positive\_bound}}
asserts the liminf inequality and the exact positive-set conclusion.
The \bsrc{UnitDistance/SumProduct/WideResult.lean\#L37-L111}{final implications} use the
\bsrc{UnitDistance/BinaryTower/SumSupply.lean\#L20}{field theorem},
\bsrc{UnitDistance/SumWide/Compact.lean\#L45}{radial comparison} and
\bsrc{UnitDistance/SumProduct/ReserveGap.lean\#L105}{rate calculation}.
All finite data for these implications are in the repository.
Proposition~\ref{prop:interval} is a separate diagnostic calculation
with its complete rational test above.

\subsection{Checking the repositories}
Use the pinned Lean 4.35.0-rc2 toolchain and the Lake manifest
from each revision. The complete revision identifiers are
linked below.
\begin{center}\small
\begin{tabular}{@{}ll@{}}

84a & \href{https://github.com/spiderduckpig/planar-unit-distances-1048048/tree/8c5d817589d5ce0c64b8577347da6f4b0590650c}{\texttt{8c5d817589d5ce0c64b8577347da6f4b0590650c}}\\
84b & \href{https://github.com/spiderduckpig/real-sum-product-1898969/tree/eb2089e0feb21988d1a6eda163854896fd91997d}{\texttt{eb2089e0feb21988d1a6eda163854896fd91997d}}\\
\end{tabular}
\end{center}
\noindent In each clean checkout run

\begin{verbatim}
lake exe cache get
lake build Challenge Solution
lake env leanchecker --fresh -v Solution
\end{verbatim}

\noindent The independent specifications in the challenge files
contain comparison placeholders. The proofs in the solution files
do not import them. The comparison configurations permit only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The following files give the source notices, licenses, theorem
metadata and exact comparison settings.

\begin{itemize}

\item Planar unit distances\enspace \asrc{Challenge.lean}{statement} $\cdot$ \asrc{Solution.lean}{proof} $\cdot$ \asrc{comparator.json}{comparison} $\cdot$ \asrc{NOTICE}{notices} $\cdot$ \asrc{formalization.yaml}{metadata}.

\item Real sum-product\enspace \bsrc{Challenge.lean}{statement} $\cdot$ \bsrc{Solution.lean}{proof} $\cdot$ \bsrc{comparator.json}{comparison} $\cdot$ \bsrc{NOTICE}{notices} $\cdot$ \bsrc{formalization.yaml}{metadata}.

\end{itemize}

\clearpage

\renewcommand{\running}{References}

\end{document}